\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.05in,includefoot]{geometry}
\usepackage{array,booktabs}
\usepackage{listings}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,pdftitle={Counterexamples to Eleven Questions in Algebra},pdfauthor={}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title[Counterexamples to Eleven Questions]{Counterexamples to Eleven Questions in Algebra}
\author{}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{January 3, 2027}
\begin{document}
\begin{abstract}
A complete associative topological ring all of whose closed commutative subrings are compact need not be compact (Arnautov, recorded by 1982).
The variety of power-commutative algebras in characteristic zero is not finitely based (Gainov, recorded by 1982), also answering Shirshov's ring-theoretic question of 1958.
An element in the locally nilpotent radical of an Engel Lie algebra can have right multiplication outside the locally nilpotent radical of its multiplication algebra (Zhevlakov, recorded by 1982).
We give a direct counterexample to Slin'ko and Shestakov's right-representation PI question (1974), whose negative answer also follows from Pchelintsev (1985) and classical structure theorems.
We give a higher-order family of counterexamples to Kaptsov's first cosymmetry question (recorded by 1982), whose negative answer follows from Sanders--Wang (2000).
A finitely generated subalgebra containing an ideal with nil quotient in a finite-rank nonunital free associative algebra need not have finite codimension (Kolotov, recorded by 1982).
Freeness of subalgebras of free associative algebras over a countable field is not relatively first-order axiomatizable (Kolotov--L'vov, recorded by 1982).
A nonunital ring can satisfy an identity of degree five with coefficient one but no multilinear identity of that degree with an odd coefficient, and the class of subdirect products of division rings is not axiomatizable (L'vov, recorded by 1982).
Invariants of finite-dimensional restricted Lie algebras of derivations of free associative algebras need not be free (Kharchenko, 1981); the same example answers a Hopf-algebra question of Ferreira--Murakami--Paques (2003/2004).
Finally, the associative part of the variety generated by all algebras of dimension \(n\) need not be defined by the signed Capelli identities of order \(n+1\) (Grishin, 1993).

\end{abstract}
\maketitle
\vspace{-2em}
\begingroup\small\setcounter{tocdepth}{1}
\let\originaltocsection\tocsection
\def\tocsection#1#2#3{\originaltocsection{#1}{#2}{#3%
  \ifcsname tocproblem#2\endcsname\space(Problem \csname tocproblem#2\endcsname)\fi}}
\expandafter\def\csname tocproblem2\endcsname{1.13}
\expandafter\def\csname tocproblem3\endcsname{1.27}
\expandafter\def\csname tocproblem4\endcsname{1.61}
\expandafter\def\csname tocproblem5\endcsname{1.131}
\expandafter\def\csname tocproblem6\endcsname{2.47(a)}
\expandafter\def\csname tocproblem7\endcsname{2.50}
\expandafter\def\csname tocproblem8\endcsname{2.52}
\expandafter\def\csname tocproblem9\endcsname{2.67}
\expandafter\def\csname tocproblem10\endcsname{2.73}
\expandafter\def\csname tocproblem11\endcsname{2.115}
\expandafter\def\csname tocproblem12\endcsname{3.32}
\tableofcontents\endgroup
\vspace{-1.7em}
\section{Introduction}
The \emph{Dniester Notebook} \cite{dn} originated at the First All-Union Symposium on Ring and Module Theory in Kishinev in 1968. Its first three editions appeared in 1969, 1976 and 1982. The fourth edition (1993) reproduces the third edition in its first two parts, with minor editorial changes, and adds a third part of new questions. We use the numbering of the fourth edition and distinguish a question recorded by 1982 from one whose date of first publication is known more precisely.

\medskip
\noindent\textit{Compactness.}
Arnautov's question \cite[Problem~1.13, p.~4]{dn} asks whether a complete associative topological ring must be compact when all of its closed commutative subrings are compact. This property implies monocompactness: each element belongs to the closure of its commutative singly generated subring, which is then compact. Ursul \cite[Theorem~1]{ursul2001mono} proved that a locally compact, compactly generated monocompact PI-ring is compact. In Section~2 we construct a complete, locally compact unital ring with a compact open ideal and with the property required by Arnautov, whose quotient by that ideal is infinite and discrete. Its commutation relation confines each commutative subring to finitely many cosets of the compact ideal.

\medskip
\noindent\textit{Commutative powers.}
In his 1958 survey on rings close to associative rings, Shirshov \cite{shirshov1958pc} asked whether rings with commutative powers can be defined by finitely many identities. Gainov subsequently posed the characteristic-zero algebra version \cite[Problem~1.27, p.~5]{dn}. The condition concerns commutativity of each singly generated subalgebra, rather than associativity of all powers of an element. Kislitsin \cite{Kislitsin2015} gave a seven-dimensional commutative algebra with no finite basis of its own identities, whereas Gainov asks for a basis for the entire variety. We prove that commutativity of powers has no finite identity basis over any field of characteristic zero. The proof counts substitution consequences in the antisymmetric part of the space of commutative binary trees; an asymptotic dimension inequality excludes every finite degree bound. It also gives a finite-dimensional counterexample to each proposed finite bound.

\medskip
\noindent\textit{Engel Lie algebras.}
Zhevlakov asked whether membership of an element in the locally nilpotent radical of an Engel Lie algebra is equivalent to membership of its multiplication operator in the locally nilpotent radical of the associative multiplication algebra \cite[Problem~1.61, p.~8]{dn}. The question was recorded by 1982. It was still listed among open problems in the 2022 survey of Mescherina, Blagovisnaya and Pihtilkova \cite[Problem~10]{meshcherina2022engel}. Here Engel means that each individual inner derivation is nilpotent, as in \cite{IntroZelmanov}, without a common nilpotence bound. Infinite-dimensional nil algebras in positive characteristic go back to Golod \cite{D250Golod}. Our separated-block argument adapts the aligned positions and signed-permutation test of Smoktunowicz and Ziembowski \cite[Section~3]{smoktunowicz2014engel}, whose differential extension separates local nilpotence from Jacobson radical behavior. In our example over every finite prime field, all inner derivations are nilpotent, but an element in the locally nilpotent radical has a multiplication operator outside the locally nilpotent radical of the multiplication algebra.

\medskip
\noindent\textit{Alternative representations.}
Slin'ko and Shestakov introduced right representations of algebras in a variety and asked in 1974 whether the associative algebras of representations of an alternative PI-algebra must also satisfy polynomial identities \cite[Section~2.5, Question~4]{D1131SS}; see also \cite[Problem~1.131, p.~15]{dn}. In 1983 Shestakov obtained an affirmative result for finitely generated alternative PI-algebras \cite[Theorem~2.1]{D1131Sh}. The distinction between finitely generated and arbitrary algebras is essential here. Using characteristic-three commutative alternative algebras of vector type, we exhibit an alternative PI-algebra whose associative algebra generated by the right multiplications satisfies no nonzero polynomial identity. In particular, its universal associative algebra of right alternative representations is not a PI-algebra. Pchelintsev \cite[Theorem~6]{D1131Pch} had already constructed a prime commutative alternative algebra of nil index three, from which the negative answer follows by Posner's and Jacobson's theorems; see the remark following the proof. Our argument uses his multiplication table and separates individual words directly.

\medskip
\noindent\textit{Cosymmetries.}
The first question attributed to A.~V.~Kaptsov in \cite[Problem~2.47, p.~35]{dn} concerns a differential-polynomial operation now written as the cosymmetry equation: the existence of a polynomial cosymmetry whose order is larger than the order of an evolution equation was proposed to force infinitely many independent polynomial cosymmetries. Conservation laws and their variational derivatives were studied by O.~V.~Kaptsov \cite{IntroKaptsov}, and by Sanders and Wang \cite{IntroSW97,D247SW}. In particular, Sanders and Wang's seventh-order example in \cite[Theorem~11 and Remark~12]{D247SW}, together with the variational derivative of the product of a cosymmetry and the translation symmetry, already yields a negative answer to this first question. We give a different explicit family of evolution equations of unbounded odd orders with finite-dimensional full polynomial cosymmetry spaces and a cosymmetry of strictly higher order. Our proof uses ordinary-degree symbols and a complex resonance point depending on the equation but not on the cosymmetry order, and treats both parities. The second question in Problem~2.47, concerning the evolutionary centralizer when the cosymmetry space is infinite-dimensional, is distinct.

\medskip
\noindent\textit{Nil quotients and subalgebras.}
Kolotov \cite[Problem~2.50, p.~35]{dn} asked whether a finitely generated subalgebra of a finite-rank free associative algebra has finite codimension if it contains a two-sided ideal with nil quotient. The result of Golod \cite{D250Golod} does not provide a finite homogeneous presentation of an infinite-dimensional nil algebra. The construction in \cite[Theorem~3.7]{D250OAI}, formalized in the pinned source \cite{D250LeanCoeff,D250LeanMatrix}, gives an infinite-dimensional graded algebra over the field of two elements, with finitely many homogeneous defining relations and a matrix-nil augmentation ideal. We use these precise formally proved ring properties. Passing to even word lengths and adjoining the defining ideal produces a finitely generated subalgebra of infinite codimension, giving the required counterexample.

\medskip
\noindent\textit{Relative axiomatizability.}
Subalgebras of free associative algebras need not themselves be free. Bergman's 1979 note \cite{bergman1979chains} gives a chain of free subalgebras whose union is not free. Kolotov and L'vov asked whether the freeness of a subalgebra could be axiomatized relative to a free associative ambient algebra in the language expanded by a predicate for the subalgebra \cite[Problem~2.52, pp.~35--36]{dn}. To distinguish this logical question from failure of closure under unions, we use Bergman's four-generator formulas and their branching iteration at the nodes of trees indexed by countable ordinal ladders. This yields, over each countable field, a pair with free distinguished subalgebra and an elementarily equivalent pair with nonfree distinguished subalgebra, with both ambient algebras free.

\medskip
\noindent\textit{Multilinear identities.}
L'vov asked whether, in an associative ring satisfying an integer-coefficient polynomial identity of total degree $d$ with relatively prime coefficients, there is a multilinear identity of the same degree having a coefficient equal to $1$ \cite[Problem~2.67, p.~37]{dn}. A related formulation in \cite[Question~10.2]{d267BRV} concerns the coefficient ideal of a T-ideal and omits the multilinearity requirement. Our counterexample concerns the stated multilinear question: a finite nonunital ring of characteristic four satisfies a primitive polynomial identity of degree five, whereas every multilinear identity of degree five has even coefficients. The verification uses exact arithmetic in the additive group of a truncated free ring.

\medskip
\noindent\textit{Division ring quotients.}
L'vov also asked whether subdirect products of division rings form an axiomatizable class \cite[Problem~2.73, p.~37]{dn}. Such rings admit surjective homomorphisms to division rings separating every nonzero element. Andrunakievich and Andrunakievich \cite{andrunakievich1983subdirect} gave structural characterizations of these rings in terms of ideals in 1983. The logical obstruction here is different. Lam and Dugas \cite[Example~5.2]{LamDugas2005} used quaternion division specializations to separate elements of a ring. We construct quaternion algebras over a fixed ground field with sets of indeterminates of different cardinalities. The smaller algebra has no division ring quotient, whereas the larger one is a subdirect product of division rings; their elementary equivalence proves nonaxiomatizability. In fact, for any proposed set of infinitary sentences, the numbers of indeterminates can be chosen to make the two algebras indistinguishable by that set.

\medskip
\noindent\textit{Constants of derivations.}
In his 1981 paper on constants of derivations of prime rings, Kharchenko asked whether constants of a finite-dimensional restricted Lie algebra of derivations of a free associative algebra must be free \cite[Section~6, Question~1]{D2115Kha}; see also \cite[Problem~2.115, p.~41]{dn}. Bergman's earlier example shows that constants of a single derivation can fail to be free \cite{IntroBergmanDerivation}, but without the required finite-dimensional restricted action. Ferreira \cite{D2115Ferreira} proved freeness under further triangularity and slice conditions. Ferreira, Murakami and Paques \cite[Section~3]{D2115FMP} formulated the analogous question for actions of finite-dimensional Hopf algebras in a 2003 preprint, published in 2004. We construct a single derivation with zero restricted $p$th power over every field of characteristic $p>0$, whose algebra of constants is not free. The same derivation yields a counterexample to the Hopf-algebra formulation.

\medskip
\noindent\textit{The Capelli identity.}
Razmyslov's work \cite{IntroRazmyslov} placed Capelli identities in the structure theory of PI-algebras; Zubrilin \cite{IntroZubrilin} extended this theory to algebras of arbitrary finite signature over fields and Noetherian rings. Finite-dimensional algebras satisfy Capelli identities by alternation. Grishin's 1993 question \cite[Problem~3.32, p.~51]{dn} asks whether the intersection of the variety generated by all $n$-dimensional algebras with the associative variety is exactly the variety defined by the signed Capelli identity of order $n+1$. The answer is negative over every field. An identity obtained by applying a trace-zero commutator of left multiplications to an alternating $n$-linear map holds in every $n$-dimensional algebra; a truncated free associative algebra satisfies the relevant Capelli identity but fails this further identity. We give examples for $n=3$ in characteristic different from three and for $n=5$ in all characteristics.

\section[Complete topological rings with compact commutative subrings]{Complete topological rings with compact commutative subrings}

Arnautov asked whether a complete associative topological ring is compact whenever all its closed commutative subrings are compact \cite[Problem~1.13]{dn} (recorded by 1982). A ring is called monocompact if every element belongs to a compact subring. Ursul \cite[Lemma~1]{ursul2001mono} proved that a locally compact monocompact ring with compactly generated additive group is compact. We construct a noncompact ring satisfying Arnautov's hypothesis, even with an identity and a compact open ideal.

\begin{theorem}\label{thm:arnautov}
There is a Hausdorff, complete, locally compact associative topological ring with identity which is not compact, although every closed commutative subring is compact.
\end{theorem}

\begin{proof}
Give $k=\mathbb F_3$ the discrete topology. Put
\[
 V=\bigoplus_{n\geq 1} k,\qquad
 K=\prod_{1\leq i<j} k,
\]
with the discrete topology on $V$ and the product topology on $K$. For $v=(v_i),w=(w_i)\in V$, define the alternating bilinear map
\[
 b(v,w)=(v_iw_j-v_jw_i)_{i<j}\in K.
\]
On the additive group $R=k\times V\times K$, with its product topology, set
\[
 (a,v,u)(c,w,z)=(ac,aw+cv,az+cu+b(v,w)).
\]
Bilinearity gives distributivity. Both products of the three elements
$(a,v,u),(c,w,z),(e,s,h)$, in their given order with either association, are
\[
 \begin{aligned}
 &\bigl(ace,\ ac\,s+ae\,w+ce\,v,\\
 &\qquad ac\,h+ae\,z+ce\,u+e\,b(v,w)+a\,b(w,s)+c\,b(v,s)\bigr).
 \end{aligned}
\]
Thus $R$ is associative, with identity $(1,0,0)$. All its operations are continuous: scalar multiplication is continuous on the specified factors, and $b$ is continuous because $V\times V$ is discrete.

The group $K$ is Hausdorff and compact. For compactness, enumerate its coordinate pairs. If an open cover admits no finite subcover, recursively choose nested cylinders fixing successive coordinates, each of which still has no finite subcover (there are only finitely many possible values of the next coordinate). Their intersection contains a point. Some member of the cover contains this point and therefore contains one of the chosen cylinders, a contradiction. The subgroup $\{0\}\times\{0\}\times K$ is a compact open two-sided ideal of $R$. To check completeness, let $(a_\lambda,v_\lambda,u_\lambda)$ be an additive Cauchy net. Its coordinates in $k$ and $V$ are eventually constant, by discreteness. For every pair $i<j$, the coordinate $(u_\lambda)_{ij}$ is also eventually constant. These coordinate limits define an element of $R$, to which the net converges in the product topology. Hence $R$ is Hausdorff, locally compact and complete. The projection to $V$ is continuous and surjective; since $V$ is an infinite discrete space, $R$ is not compact.

Let $C$ be a commutative subring of $R$, and let $W$ be its projection to $V$. For $v,w\in W$, choose elements of $C$ projecting to $v,w$. Their commutator is $(0,0,2b(v,w))$, which is zero. Thus all the minors $v_iw_j-v_jw_i$ vanish. If $W$ contains a nonzero $v$, choose $i$ with $v_i\ne 0$. The vanishing of the minors gives $w_j=(w_i/v_i)v_j$ for every $j$, so $W\subseteq kv$. If $W=0$, take $v=0$. In either case
\[
 C\subseteq k\times kv\times K,
\]
a compact subset of $R$, since the first two factors are finite. If $C$ is closed, it is a closed subset of that compact set and therefore compact.
\end{proof}

\section[Algebras with commutative powers]{The nonfinite basis of algebras with commutative powers}
\label{sec:pcbasis}
An algebra has \emph{commutative powers} if the subalgebra generated by each element is commutative. This property is also called power-commutativity; it does not require that these subalgebras be associative \cite{darpo2009pc}. Shirshov asked in 1958 whether the class of all nonassociative rings with commutative powers admits a finite system of defining identities \cite[pp.~17--18]{shirshov1958pc}. Gainov posed the corresponding question for algebras over fields of characteristic zero, recorded by 1982 \cite[p.~5]{dn}.

\begin{theorem}\label{thm:pcbasis}
Over every field of characteristic zero, the variety of algebras with commutative powers is not defined by finitely many identities. For every integer $D$, there is a finite-dimensional algebra satisfying every identity
\[
 [u(x),v(x)]=0,\qquad |u|+|v|\le D,
\]
where $u,v$ are nonempty bracketed words in one variable, but not having commutative powers. The conclusion also holds for unital algebras.
\end{theorem}

\begin{corollary}\label{cor:pcshirshov}
The class of rings with commutative powers in Shirshov's question is not defined by finitely many ring identities.
\end{corollary}

We prove Theorem~\ref{thm:pcbasis} by bounding the number of independent substitution generators in an exterior square of a free commutative nonassociative algebra.

\subsection{Reduction to substitutions}
Fix a characteristic-zero field $k$. We work first with nonunital algebras. Let $C$ be the free commutative nonassociative algebra on $x$ over $k$. Its basis consists of unordered rooted full binary trees with all leaves labeled $x$: the product of two trees is obtained by making them children of a new root. Write $C_n$ for the span of the trees with $n$ leaves and $W=\bigwedge^2 C$, graded by total leaf count. For $a\in C$, substitution of $a$ for $x$ gives an endomorphism $\sigma_a$ of $C$ and acts diagonally on $W$. Let
\[
 S_D=\operatorname{span}_k\{\sigma_a(w): a\in C,\ w\in W_d,\ d\le D\}.
\]
This is stable under substitutions and is graded: substitutions $x\mapsto tx$ multiply the degree-$n$ component by $t^n$, and interpolation over the infinite field $k$ extracts each component of a finite sum.

\begin{lemma}\label{lem:pc_reduction}
If the variety of algebras with commutative powers is finitely based, then $S_D=W$ for some $D$.
\end{lemma}
\begin{proof}
The one-variable commutators $[u(x),v(x)]$ define the variety, since all bracketed words span the subalgebra generated by $x$. Here and below $[b,c]=bc-cb$. Let $J$ be the fully invariant ideal generated by all these commutators in the absolutely free nonassociative algebra on countably many generators. Its quotient satisfies the commutator identities, so every identity of the variety belongs to $J$, by evaluation on the free generators. The union of the fully invariant ideals generated by finite subfamilies is a directed union and is fully invariant, hence equals $J$. Thus a finite basis of arbitrary identities would imply that the commutators of total length at most some $D$ suffice.

Suppose $(S_D)_M\ne W_M$. Choose a linear functional $\omega$ on $W_M$ vanishing on $(S_D)_M$ but not identically zero, and extend it by zero to the other degrees. Set
\[
 B=C\big/\bigoplus_{j\ge M}C_j.
\]
Identify $B$ as a vector space with its natural graded section in $C$. On $E=B\oplus k e$ define
\[
 (b+\alpha e)(c+\beta e)=bc+\omega(b\wedge c)e.
\]
In particular $e$ annihilates $E$. The $B$-component of any word evaluated at $z=b+\alpha e$ is its ordinary commutative evaluation at $b$. Consequently, if $U,V$ are words,
\[
 [U(z),V(z)]=2\omega\bigl(U_B(b)\wedge V_B(b)\bigr)e.
\]
If $|U|+|V|\le D$, the weight-$M$ wedge component of the untruncated evaluation is in $S_D$ by its definition. Truncation does not affect that component, since any two positive degrees summing to $M$ are both less than $M$. Thus $E$ satisfies every commutator of total length at most $D$. On the other hand, $\omega$ is nonzero on a basis wedge $u\wedge v\in W_M$, and evaluating the corresponding commutator on $x\in E$ yields $2\omega(u\wedge v)e\ne0$. This contradicts the sufficiency of the bounded-length identities.
\end{proof}

For homogeneous $p\in C_j$, $j\ge2$, denote by $D_p$ the derivation with $D_p(x)=p$. It replaces one leaf at a time and sums the resulting trees. Extend it to $W$ by $D_p(u\wedge v)=D_p(u)\wedge v+u\wedge D_p(v)$. Any substitution-stable linear subspace is stable under $D_p$: extract the coefficient of $t$ in the substitution $x\mapsto x+tp$ using interpolation. Put
\[
 Q_n=W_n\Big/\sum_{j=2}^{n-2}D_{C_j}(W_{n-j+1}),\qquad
 q_n=\dim Q_n\quad(n\ge3),
\]
where the sum denotes the span of all indicated images. We have $W_1=W_2=0$. Choose $q_n$ basis representatives of $Q_n$. Induction on degree shows that the substitution-stable span of these representatives for $n\le D$ equals $S_D$: any $W_n$ is spanned by its representatives and images of lower degrees, which are already in the span by derivative stability.

\subsection{A bound on the derivative quotients}
Write $t_i=\dim C_i$ and $U:C\to C$, $U(a)=xa$.
\begin{lemma}\label{lem:pctail}
For every $n\ge5$, $q_n\le t_{n-3}$.
\end{lemma}
\begin{proof}
Let $F:W_n\to k$ be a linear functional vanishing on the derivatives in the definition of $Q_n$, and put $\ell(a)=F(x\wedge a)$ on $C_{n-1}$. If $|a|,|b|\ge2$ and $|a|+|b|=n$, applying $F$ to $D_a(x\wedge b)$ yields
\[
 F(a\wedge b)=-\ell(D_ab),\qquad
 \ell(D_ab+D_ba)=0. \tag{\text{S}}\label{eq:pcS}
\]
In particular $F$ is determined by $\ell$. For homogeneous $p,a,b$ of degrees at least two summing to $n+1$, apply $F$ to $D_p(a\wedge b)$ and use \eqref{eq:pcS}:
\[
 0=-\ell(D_{D_pa}b+D_aD_pb)
   =\ell(D_bD_pa-D_aD_pb).
\]
Thus
\[
 \ell(D_aD_pb-D_bD_pa)=0. \tag{\text{T}}\label{eq:pcT}
\]
Let $g=x^2$ and $\psi=\ell\circ U$. If $|a|,|b|\ge2$ and $|a|+|b|=n-1$, use \eqref{eq:pcT} on $(a,b,g)$, in the roles $p=a$, first derivative $D_b$, second argument $g$. This gives $\ell(D_bD_ag)=\ell(D_gD_ab)$. Since $D_ag=2U(a)$, $D_bU(a)=ab+U(D_ba)$ and \eqref{eq:pcS} gives $\ell(D_gD_ab)=-2\psi(D_ab)$, it follows that
\begin{equation}\label{eq:pc1}
 \ell(ab)=-\psi(D_ab+D_ba).
\end{equation}
Expanding $D_aU(b)=ab+U(D_ab)$ in \eqref{eq:pc1} gives
\begin{equation}\label{eq:pc2}
 \ell(D_aU(b))=-\psi(D_ba).
\end{equation}
Next take $|a|+|b|=n-2$, both at least two. By \eqref{eq:pcS} on $U(a),U(b)$, followed by \eqref{eq:pc2},
\[
 0=-\psi(D_bU(a)+D_aU(b))
   =-2\psi(ab)-(\psi\circ U)(D_ba+D_ab).
\]
Consequently
\begin{equation}\label{eq:pc3}
 \psi(ab)=-\tfrac12(\psi\circ U)(D_ab+D_ba).
\end{equation}
If $\ell\circ U^2$ vanishes on $C_{n-3}$, then $\psi$ vanishes on $C_{n-2}$: each basis tree of this degree has root product $xt$ or root product $ab$ with both factors of degree at least two, so use $\psi U=0$ or \eqref{eq:pc3}, respectively. The same dichotomy and \eqref{eq:pc1} show $\ell=0$ on $C_{n-1}$. Then $F=0$. The linear map $F\mapsto\ell\circ U^2$ therefore embeds $Q_n^*$ into $C_{n-3}^*$, proving the bound.
\end{proof}

\subsection{A necessary inequality}
Let $T(z)=\sum_{n\ge1}t_nz^n$, with radius of convergence $\rho$. Unordered root splitting gives
\begin{equation}\label{eq:pcTgen}
 T(z)=z+\tfrac12\bigl(T(z)^2+T(z^2)\bigr).
\end{equation}
There are $\frac1n\binom{2n-2}{n-1}$ plane full binary rooted trees with $n$ leaves (by the usual root-splitting recursion and its quadratic generating function). An unordered tree has at most $2^{n-1}$ plane realizations, so
\[
 \frac{4^{n-1}}{2^{n-1}n(2n-1)}\le t_n\le4^{n-1}.
\]
Here $\binom{2n-2}{n-1}\ge4^{n-1}/(2n-1)$ since it is the largest binomial coefficient in its row. Hence $1/4\le\rho\le1/2$.

For $0<z<\rho$, differentiation in \eqref{eq:pcTgen} gives
\[
 (1-T(z))T'(z)=1+zT'(z^2)>0.
\]
Thus $T(z)<1$. Its monotone limit $T(\rho)$ is the sum of the series at $\rho$ and is at most $1$. If it were strictly less than $1$, the quadratic relation would give $2\rho+T(\rho^2)<1$. Choose $r\in(\rho,\sqrt\rho)$ with $2r+T(r^2)<1$. For $|z|<r$, the binomial series defining $1-\sqrt{1-2z-T(z^2)}$ converges holomorphically, since $|2z+T(z^2)|<1$. Near zero it equals $T(z)$ by \eqref{eq:pcTgen}; this contradicts the radius $\rho$. Therefore
\begin{equation}\label{eq:pcrho}
 T(\rho)=1,\qquad 2\rho+T(\rho^2)=1,\qquad
 \lim_{z\uparrow\rho}T'(z)=+\infty.
\end{equation}
The last assertion follows from the derivative identity and the positive numerator.

Let $H_{d,M}$ be the number of unordered multisets of $d$ basis trees of total leaf count $M$, and $H_d(z)=\sum_M H_{d,M}z^M$. For one chosen representative $f\in W_d$, its substitution values in weight $M$ span a space of dimension at most $H_{d,M}$. Indeed, expand $\sigma_a(f)$ in the coefficients of $a$ in the tree basis. This is homogeneous of degree $d$ in those coefficients. Each monomial is specified by one multiset of $d$ input trees, and its contribution in weight $M$ requires their total leaf count to be $M$. Hence, if $S_D=W$, we must have the coefficientwise inequality
\begin{equation}\label{eq:pcineq}
 W(z):=\sum_M (\dim W_M)z^M
       =\frac{T(z)^2-T(z^2)}{2}
       \ \le\ \sum_{d=3}^D q_d H_d(z).
\end{equation}
The multiset generating function is
\[
 \sum_{d\ge0}H_d(z)s^d
 =\prod_{n\ge1}(1-sz^n)^{-t_n}
 =\exp\left(\sum_{j\ge1}T(z^j)s^j/j\right),
\]
the second equality following from the formal logarithm. Set $h_d=H_d(\rho)$. For fixed $d$, $H_d(z)$ is a polynomial in $T(z),\ldots,T(z^d)$; its partial derivative in the first argument equals $H_{d-1}(z)$. All other argument derivatives in $z$ remain bounded as $z\uparrow\rho$, since $\rho^j<\rho$ for $j\ge2$. The $h_d$ are finite by \eqref{eq:pcrho}. Differentiate the coefficientwise inequality for $0<z<\rho$, divide by $T'(z)$, and let $z\uparrow\rho$. Since
\[
 W'(z)/T'(z)=T(z)-zT'(z^2)/T'(z)\longrightarrow1,
\]
we obtain the necessary condition
\begin{equation}\label{eq:pcnecessary}
 1\le\sum_{d=3}^D q_d h_{d-1}.
\end{equation}

\subsection{Exact finite and infinite-tail bounds}
The insertion matrices giving $Q_d$ have integer entries in the tree wedge basis. The following table gives the dimensions and ranks of these matrices modulo the prime $1009$. A nonzero modular minor is a nonzero integer minor, so these ranks are lower bounds on the ranks over any characteristic-zero field, and the deficits are upper bounds for the $q_d$.
\[
\begin{array}{c|rrrrrrrrrr}
 d&3&4&5&6&7&8&9&10&11&12\\\hline
 \dim W_d&1&1&3&5&11&21&46&95&207&445\\
 \text{rank mod }1009&0&1&2&5&9&20&42&90&193&424\\
 q_d\text{ upper}&1&0&1&0&2&1&4&5&14&21
\end{array}
\]
The exact enumeration is supplied below.

For an infinite-tail bound set
\[
 K=\prod_{n\ge2}(1-\rho^{n-1})^{-t_n}.
\]
This converges since $-\log(1-\rho^{n-1})\le\rho^{n-1}/(1-\rho)$ and $\sum t_n\rho^n=1$. Separating the degree-one tree from the multiset series, put
$G(s)=\prod_{n\ge2}(1-s\rho^n)^{-t_n}$. Its coefficients $g_j$ are nonnegative, so
$h_d=\sum_{j\le d}\rho^{d-j}g_j\le\rho^dG(1/\rho)=K\rho^d$.
By Lemma~\ref{lem:pctail},
\begin{equation}\label{eq:pctail}
 \sum_{d\ge13}q_d h_{d-1}
 \le K\rho^2\left(1-\sum_{n=1}^9t_n\rho^n\right).
\end{equation}

For completeness we give the exact rational bounds used in the numerical certificate. Compute $t_1,\ldots,t_{50}$ from
\[
 t_1=1,\qquad
 t_n=\sum_{1\le i<n-i}t_it_{n-i}+
 \begin{cases}t_{n/2}(t_{n/2}+1)/2,&2\mid n,\\0,&2\nmid n.\end{cases}
\]
Write $L(r)=\sum_{n=1}^{50}t_nr^n$ and $H(r)=L(r)+(4r)^{51}/(4(1-4r))$ for $0\le r<1/4$. The Catalan upper bound gives $L(r)\le T(r)\le H(r)$. With
\[
 r_-=4026974/10^7,\qquad r_+=4026976/10^7,
\]
one checks $2r_-+H(r_-^2)<1<2r_++L(r_+^2)$. Strict monotonicity in \eqref{eq:pcrho} gives $r_-<\rho<r_+$. Logarithmic differentiation of the multiset series in $s$ gives
$h_0=1$ and $jh_j=\sum_{i=1}^j T(\rho^i)h_{j-i}$. In this recursion use $T(\rho)=1$ and the rational upper bounds $H(r_+^i)$ for $2\le i\le11$, rounding up to denominator $10^{12}$. The resulting head bound is
\[
 \sum_{d=3}^{12}q_dh_{d-1}<808/1000.
\]
To bound $K$, use its product through $n=10$ evaluated at $r_+$ and bound the log of the residual product by
\[
 b=\frac{1-\sum_{n=1}^{10}t_n r_-^n}{r_-(1-r_+^{10})}.
\]
Indeed $-\log(1-\rho^{n-1})\le\rho^{n-1}/(1-\rho^{10})$ for $n\ge11$, and $T(\rho)=1$. Use
\[
 \exp(b)\le\sum_{j=0}^{16}\frac{b^j}{j!}
       +\frac{b^{17}/17!}{1-b/18},
\]
valid for $0\le b<18$ by bounding the ratios of successive terms of the residual series. The rational certificate verifies $K<504/100$ and the right side of \eqref{eq:pctail} is less than $174/1000$. Together these give
\[
 \sum_{d\ge3}q_d h_{d-1}<982/1000<1,
\]
contrary to \eqref{eq:pcnecessary} for every finite $D$.

Here are the exact certificates. Both listings are compatible with the Python interpreter of SageMath. The modular elimination and all asserted inequalities use exact arithmetic; the printed decimal approximations in the second listing are not used in the proof.

\begingroup\small
\begin{lstlisting}
# Exact finite-field lower ranks of insertion matrices.
from collections import Counter
from functools import lru_cache
prime = 1009
N = 12
x = 'x'
def product(a,b):
    a,b = sorted((a,b))
    return '('+a+b+')'
trees={1:[x]}
for n in range(2,N):
    trees[n]=sorted({product(a,b) for i in range(1,n)
                     for a in trees[i] for b in trees[n-i]})
def children(t):
    assert t[0]=='(' and t[-1]==')'
    i=1
    if t[i]=='x': return x,t[i+1:-1]
    bal=0
    for j in range(i,len(t)-1):
        bal += (t[j]=='(')-(t[j]==')')
        if bal==0:return t[i:j+1],t[j+1:-1]
    raise ValueError(t)
def wedge_basis(n):
    return sorted({tuple(sorted((a,b))) for i in range(1,n)
                   for a in trees[i] for b in trees[n-i] if a!=b})
@lru_cache(None)
def deriv(p,t):
    if t==x:return {p:1}
    a,b=children(t); r=Counter()
    for u,c in deriv(p,a).items():r[product(u,b)]+=c
    for u,c in deriv(p,b).items():r[product(a,u)]+=c
    return dict(r)
def addwedge(r,a,b,c):
    if a<b:r[a,b]+=c
    if b<a:r[b,a]-=c
for n in range(3,N+1):
    basis=wedge_basis(n); ix={w:i for i,w in enumerate(basis)}
    piv={}; numrows=0
    for k in range(2,n-1):
        for p in trees[k]:
            for a,b in wedge_basis(n-k+1):
                row=Counter()
                for u,c in deriv(p,a).items():addwedge(row,u,b,c)
                for v,c in deriv(p,b).items():addwedge(row,a,v,c)
                r={ix[w]:c%prime for w,c in row.items() if c%prime};numrows+=1
                while r:
                    j=max(r);c=r[j]
                    if j not in piv:
                        inv=pow(c,-1,prime)
                        piv[j]={k:v*inv%prime for k,v in r.items()}
                        break
                    for col,v in piv[j].items():
                        d=(r.get(col,0)-c*v)%prime
                        if d:r[col]=d
                        else:r.pop(col,None)
    print(n,len(basis),numrows,len(piv),len(basis)-len(piv))
\end{lstlisting}
\endgroup

\begingroup\small
\begin{lstlisting}
# Exact rational numerical bounds; no floating-point arithmetic in assertions.
from fractions import Fraction as Q
N=50
t=[0]*(N+1);t[1]=1
for n in range(2,N+1):
    t[n]=sum(t[i]*t[n-i] for i in range(1,(n+1)//2))
    if n%2==0:
        t[n]+=t[n//2]*(t[n//2]+1)//2
lo=Q(4026974,10**7);hi=Q(4026976,10**7)
def lower(x):
    return sum(t[n]*x**n for n in range(1,N+1))
def upper(x):
    assert 0<=x<Q(1,4)
    return lower(x)+(4*x)**(N+1)/(4*(1-4*x))
# t_n <= 4^(n-1) from planar binary Catalan bound.
assert 2*lo+upper(lo**2)<1<2*hi+lower(hi**2)
# round up to rational 10^-12 to keep denominators small.
def roundup(a):
    z=a*10**12
    return Q(-(-z.numerator//z.denominator),10**12)
p=[None,Q(1)]+[roundup(upper(hi**j)) for j in range(2,12)]
h=[Q(1)]
for j in range(1,12):
    h.append(roundup(sum(p[k]*h[j-k] for k in range(1,j+1))/j))
q={3:1,4:0,5:1,6:0,7:2,8:1,9:4,10:5,11:14,12:21}
small=sum(q[j]*h[j-1] for j in q)
assert small<Q(808,1000)
# C product split at ten. For n>=11, -log(1-rho^(n-1))
# <= rho^(n-1)/(1-rho^10). T(rho)=1.
prefix=Q(1)
for k in range(2,11):
    prefix*= (1-hi**(k-1))**(-t[k])
b=(1-sum(t[k]*lo**k for k in range(1,11)))/(lo*(1-hi**10))
# upper exp(b) by sum through 16 and geometric tail from term17.
term=Q(1);exp_upper=term
for j in range(1,17):
    term*=b/j
    exp_upper+=term
assert b<Q(18)
exp_upper+=(term*b/17)/(1-b/18)
Cup=prefix*exp_upper
assert Cup<Q(504,100)
tail=Cup*hi**2*(1-sum(t[k]*lo**k for k in range(1,10)))
assert tail<Q(174,1000)
assert small+tail<Q(982,1000)<1
# Human-readable only; the assertions above are all exact Fraction arithmetic.
print('rho interval:',lo,hi)
print('h bounds:',[(i,str(z)) for i,z in enumerate(h) if i>=2])
print('small < 0.808:',float(small))
print('C < 5.04:',float(Cup))
print('tail < 0.174:',float(tail))
print('sum < 0.982:',float(small+tail))
\end{lstlisting}
\endgroup

\subsection{Finite-dimensional witnesses and the ring formulation}
For a fixed $D$, there are arbitrarily large $M$ with $(S_D)_M\ne W_M$. Otherwise one could replace \eqref{eq:pcineq} by the same inequality with a polynomial correction on the right, which disappears after differentiation, division by $T'(z)$, and the limit $z\uparrow\rho$. The strict bound would give the same contradiction. A witness over $\mathbb Q$ can therefore be obtained by enumerating $M>D$, computing the finite coefficient matrix of all substitutions of the bounded-length wedges of weight $M$ as in the proof of \eqref{eq:pcineq}, and stopping when its row span is proper. Those coefficient vectors lie in the span of substitutions by polynomial interpolation over $\mathbb Q$, so the matrix gives the precise span $(S_D)_M$. Rational Gaussian elimination produces a nonzero functional $\omega$ as in Lemma~\ref{lem:pc_reduction}. The algebra $E$ constructed there is finite-dimensional. Extending its scalars preserves both the bounded-length identities (polynomial identities in the coefficients of arbitrary elements) and its nonzero high commutator. This gives the asserted witness over any characteristic-zero field.

Unitization preserves every commutator identity of total length at most $D$: at $a+\lambda 1$ each bracketed word expands into scalar multiples of words in $a$ of no greater length and a scalar term. Commutators involving the scalar term vanish; the remaining commutators have total length at most the original one. The nonzero high commutator in $E$ survives inclusion into its unitization. The finite-subfamily reduction of Lemma~\ref{lem:pc_reduction} also applies in the free unital algebra, so finite basability is impossible there. This finishes Theorem~\ref{thm:pcbasis}.

Finally, if finitely many ring identities defined the class of rings with commutative powers, restricting those ring identities to $\mathbb Q$-algebras would define the variety of $\mathbb Q$-algebras with commutative powers. The defining identities have integer coefficients and thus are valid algebra identities in that language. This contradicts Theorem~\ref{thm:pcbasis}, proving Corollary~\ref{cor:pcshirshov}.

\section[Locally nilpotent radicals of Engel Lie algebras]{The locally nilpotent radical and multiplication algebra of an Engel Lie algebra}
\label{sec:engelradical}

For an Engel Lie algebra $A$, Zhevlakov asked whether the inclusions $a\in L(A)$ and $R_a\in L(A^*)$ are equivalent, where $A^*$ is the associative multiplication algebra of $A$ and $L$ is the locally nilpotent radical. The question was recorded by 1982 \cite[p.~8]{dn} and is also listed in the survey \cite[Problem 10]{meshcherina2022engel}. We use the usual Engel condition: each inner derivation is nilpotent, with its nilpotence index allowed to depend on the element \cite[Section 1.8.6]{bahturin1985engel}.

\begin{theorem}\label{thm:engelradical}
For every prime $p$ there is a four-generated Engel Lie algebra $A$ over $\mathbb F_p$ with an element $a$ such that
\[
 a\in L(A),\qquad R_a\notin L(A^*).
\]
Thus Zhevlakov's equivalence is false.
\end{theorem}

A Lie or associative algebra is locally nilpotent if every finitely generated subalgebra is nilpotent. The multiplication algebra of a Lie algebra is the associative algebra generated by the right multiplication operators $R_a:x\mapsto [x,a]$ (left multiplication gives their negatives). We use nonunital generated associative algebras, unless a unit is explicitly adjoined. All the operator ideals below are also ideals generated in the unital multiplication algebra convention, and the same argument works for that convention. Operator multiplication denotes composition, with the rightmost operator applied first.

The construction uses a locally nilpotent associative algebra equipped with individually nilpotent derivations. Differential polynomial rings over locally nilpotent rings were studied by Smoktunowicz and Ziembowski \cite{smoktunowicz2014engel}; the separated-block construction below controls a fixed finite collection of multiplication and differential operators.

\subsection{Locally nilpotent radicals and the reverse implication}

We first justify the radicals used in the statement. In the associative category, an extension of a locally nilpotent algebra by a locally nilpotent ideal is locally nilpotent. Indeed, given a finite set in the extension, suppose words of length $c$ vanish in the quotient. The finitely many such words belong to the ideal, where they generate a nilpotent algebra of some index $d$. Every word of length $cd$ is a product of $d$ of these words, so vanishes. It follows that finite sums of locally nilpotent ideals are locally nilpotent: use the first ideal and the image of the second in the quotient. An arbitrary sum has the same property because each finite set of elements belongs to a finite sum. Thus the sum of all locally nilpotent ideals is the largest such ideal, denoted $L$.

For the Lie category we need the extension statement within Engel algebras. We provide its proof. Let $E$ be Engel, $J$ a locally nilpotent ideal and $E/J$ locally nilpotent. To prove $E$ locally nilpotent, restrict to a Lie subalgebra generated by a finite list and intersect $J$ with it; the assumptions persist. Thus suppose $E$ finitely generated. Its nilpotent, finitely generated quotient $E/J$ is finite-dimensional, since it is spanned by words of bounded length in a finite generating list. Choose lifts $b_1,\ldots,b_t$ of a basis of $E/J$, and let $X\subset J$ be the finite set consisting of the corrections
\[
 [b_i,b_j]-\sum_k c_{ijk}b_k
\]
to their quotient structure constants, together with the differences between the original generators of $E$ and their expressions in the lifted basis. Write $x R_{b_i}=[x,b_i]$, now regarding this as a right action and writing successive actions in their order of application. Choose $e_i>0$ with $R_{b_i}^{e_i}=0$. The Lie subalgebra $K$ of $J$ generated by
\[
 x R_{b_1}^{f_1}\cdots R_{b_t}^{f_t},
 \qquad x\in X,\quad 0\le f_i<e_i,
\]
is nilpotent and finite-dimensional. Every $x\in X$ acted on by any word in the $R_{b_i}$ belongs to $K$. To see this, induct on the word length and then the number of inversions in its sequence of indices. An ordered word is one of the displayed generators or is zero. Swap adjacent out-of-order factors using the commutator relation of inner derivations. The correction is a right multiplication by a bracket $[b_i,b_j]$ up to sign. Replacing the bracket by its quotient linear combination gives shorter words and a correction in $X$. The latter is a bracket of the preceding prefix applied to $x$ with a member of $X$, followed by the remaining suffix. Since each right multiplication acts as a derivation of the bracket, expansion of the suffix expresses it as a sum of brackets of elements of $X$ acted on by words of length at most the original length minus two. These belong to $K$ by induction, so all correction terms do as well. The swapped word has one fewer inversion.

This shows $K$ is invariant under the $R_{b_i}$ on its generating set, hence on all of $K$. The vector space $K+\operatorname{span}\{b_i\}$ is closed under brackets and contains the original generators, and therefore equals $E$. In particular $E$ is finite-dimensional.

For clarity, the finite-dimensional Engel argument used here is as follows. If $G\subseteq\operatorname{End}_k(W)$ is a finite-dimensional Lie algebra consisting of nilpotent operators on a nonzero finite-dimensional space $W$, induction on $\dim G$ gives a common nonzero kernel vector. For $G=0$ this is clear. Otherwise take a maximal proper subalgebra $P<G$. Its commutator action on $G/P$ consists of nilpotent operators: if $x^n=0$ in $\operatorname{End}_k(W)$, the commutator action of $x$ on $\operatorname{End}_k(W)$ has $(2n-1)$st power zero by the binomial expansion of commuting left and right multiplications. Since the image of $P$ acting on $G/P$ has dimension less than $\dim G$, induction gives a nonzero coset $y+P$ with $[P,y]\subset P$. The normalizer of $P$ thus properly contains $P$; maximality gives that it is $G$, so $P$ is an ideal. Its codimension is one, since otherwise a one-dimensional subalgebra of $G/P$ would lift to a strictly larger proper subalgebra. Inductively the simultaneous kernel $W_0$ of $P$ in $W$ is nonzero, and is $G$-invariant because $P$ is an ideal. Choose $z$ with $G=P+kz$. Its nilpotent restriction to $W_0$ has a nonzero kernel vector, which is annihilated by $G$. This proves the induction. Continuing on successive quotients gives a flag lowered by every operator of $G$, so products of $\dim W$ operators vanish. Applying this to the adjoint action of finite-dimensional Engel $E$ proves nilpotence. The extension statement follows. Taking finite and then arbitrary sums of locally nilpotent ideals as above therefore defines $L(E)$ in any Engel Lie algebra.

\begin{proposition}\label{prop:engelreverse}
For any Lie algebra $E$ with locally nilpotent radical $L(E)$, one has
\[
 R_a\in L(E^*)\quad\Longrightarrow\quad a\in L(E).
\]
\end{proposition}
\begin{proof}
Put $J=\{x\in E:R_x\in L(E^*)\}$. This is an ideal because $R_{[x,y]}$ is, up to sign, the commutator of $R_x,R_y$. If $x_1,\ldots,x_n\in J$, their right multiplications generate a nilpotent associative algebra of some index $c$. Every left-normed bracket word of length $c+1$ in the $x_i$ is consequently zero. All bracket words are linear combinations of left-normed words of the same length by induction using
$[x,[y,z]]=[[x,y],z]-[[x,z],y]$. Hence the Lie algebra generated by the finite list is nilpotent. Thus $J\subset L(E)$.
\end{proof}

\subsection{A graded nil algebra and nilpotent derivations}

Fix $k=\mathbb F_p$ and let $F=k\langle x_1,x_2\rangle$ be the unital free associative algebra, graded by word length. Enumerate the nonzero elements $f_j$ of its positive-degree part; this is possible since $k$ is finite. Fix $1/2<\tau<1$. For each $j\ge1$ choose positive, strictly increasing integers $N_j$ such that
\[
 (N_j\deg f_j+1)\tau^{N_j}<(2\tau-1)2^{-j-1}.
\]
Here $\deg f_j$ is the largest homogeneous degree occurring in $f_j$; such $N_j$ exist by exponential decay. Let $I_F$ be the homogeneous ideal generated by all nonzero homogeneous components of every $f_j^{N_j}$. Set $C=F/I_F$ and $B=C_{>0}$. Then $B$ is nil because each of its elements lifts to a positive-degree polynomial. We verify that $C$ has infinite dimension.

Let $r_e$ count the relators displayed in degree $e$ (with repetition if needed) and $c_n=\dim C_n$. All relators have positive degree, and since $N_j\to\infty$, only finitely many occur in each degree. The linear map $C_{n-1}\oplus C_{n-1}\to C_n$, $(u,v)\mapsto u x_1+v x_2$, is surjective for $n\ge1$. Its kernel has dimension at most $\sum_{e\le n}r_e c_{n-e}$. Indeed, lift a kernel vector to $(u_1,u_2)$ of degree $n-1$ in $F$. Express $u_1x_1+u_2x_2$ as a homogeneous linear combination of products $srv$, where $r$ is a displayed relator. If the final word $v$ is nonempty, the vector obtained by removing the last letter of $srv$ already vanishes modulo $I_F$ in both components. If $v$ is empty, write $r=r_1x_1+r_2x_2$; the corresponding vector is $(sr_1,sr_2)$, in an image of $C_{n-e}$ for $e=\deg r$. This gives the asserted dimension bound. Consequently
\[
 c_n\ge 2c_{n-1}-\sum_{e\le n}r_e c_{n-e}.
\]
If $C$ were finite-dimensional, multiply by $\tau^n$ and sum over $n\ge1$ (the relation also holds above the highest degree). Using $c_0=1$ gives
\[
 \left(1-2\tau+\sum_e r_e\tau^e\right)
       \sum_{n\ge0}c_n\tau^n\ge1.
\]
But every relator from $f_j^{N_j}$ has degree at least $N_j$, and there are at most $N_j\deg f_j+1$ such components. Thus
$\sum_e r_e\tau^e<2\tau-1$, contrary to the last inequality. Hence $C$ is infinite-dimensional. Since its generators have degree one, if $C_n=0$ at any positive degree then every higher degree is zero. Therefore $C_n\ne0$ for all $n\ge0$.

Let $h_i$ be the image of $x_i$ in $B$ and $H$ the ordinary Lie subalgebra of $B^-$ generated by $h_1,h_2$, where the superscript $-$ indicates the commutator bracket. Each $h\in H$ is nilpotent in $B$. In characteristic $p$ choose a power $e=p^s$ with $h^e=0$; the binomial expansion of commuting left and right actions gives $(\operatorname{ad}h)^e=0$. Thus $H$ is Engel.

Put $V=C$ as a graded vector space, and denote by $a\in V_0$ the vector corresponding to $1_C$. The action of $H$ on $V$ by left multiplication consists of nilpotent operators. In particular left multiplication by $h_i$ raises degree by one, and for every integer $d\ge0$ there is a sequence $i_1,\ldots,i_d\in\{1,2\}$ such that
\[
 h_{i_d}\cdots h_{i_1}a\in V_d\setminus\{0\}.
\]
Indeed the words in the images of the degree-one generators span $C_d$, which is nonzero.

Let $T=\bigoplus_{n\ge1} V^{\otimes n}$ be the nonunital tensor algebra, and $T^1=k\oplus T$ its unitization. Its unit is different from the tensor letter $a$. Extend the action of $h\in H$ on $V$ to a derivation $D_h$ of $T^1$. The relation $[D_h,D_g]=D_{[h,g]}$ follows from equality on generators, since both sides are derivations. In characteristic $p$, the $p$th power of a derivation is a derivation by the Leibniz formula; hence for $e=p^s$ with $h^e=0$, $D_h^e$ is zero on $V$ and on the unit and therefore zero on $T^1$. Write $D_i=D_{h_i}$. The $D_i$ preserve tensor length and raise the degree in $V$ of exactly one tensor factor in each Leibniz term.

\subsection{Separated tensor blocks}

For $r\in T$, denote left multiplication on $T^1$ by $L_r$. Let $S$ be the nonunital associative algebra of operators on $T^1$ generated by
\begin{equation}\label{eq:engelops}
 L_a,\quad L_aD_1,\quad L_aD_2,\quad D_1L_a,\quad D_2L_a.
\end{equation}
A useful identity, obtained by applying both sides to an arbitrary tensor and expanding the derivation, is
\begin{equation}\label{eq:engelpadded}
 (L_aD_i)L_rL_a-L_aL_r(D_iL_a)=L_{aD_i(r)a}.
\end{equation}
Indeed the two terms on the left applied to $t$ are $aD_i(rat)$ and $arD_i(at)$, respectively. Thus if $L_r,L_u,L_v\in S$, then $L_{uaD_i(r)av}\in S$.

We construct increasing integers $b_k$, elements $r_k\in V^{\otimes(b_k-1)}$, and selected positions $P_k\subset\{1,\ldots,b_k-1\}$. Set $b_0=2$, $r_0=a$. At step $k\ge1$, write $b=b_{k-1}$ and $r=r_{k-1}$, and let
\[
 V_{\le k}=\bigoplus_{j=0}^k V_j,\qquad s_k=1+\dim V_{\le k}.
\]
Choose distinct nonnegative integers $d_1<\cdots<d_{s_k}$, for instance $d_j=j$. For each $d_j$ select a word $i_1,\ldots,i_{d_j}$ with $v_j=h_{i_{d_j}}\cdots h_{i_1}a\ne0$ in $V_{d_j}$ as above. Starting separately for each such word, put
\[
 F_0=rar,\qquad F_m=(ra)D_{i_m}(F_{m-1})(ar)\quad(1\le m\le d_j),
\]
and write $F^{(j)}=F_{d_j}$ for its final value. The length of $F^{(j)}$ is $2(d_j+1)b-1$. Its central position $(d_j+1)b$ originated from the letter $a$ in $rar$. Its degree in $V$ in every term is at most $d_j$, because only $d_j$ derivations have been applied. Projection of that factor onto $V_{d_j}$ selects precisely the term in which every derivation hits this central letter, giving
\begin{equation}\label{eq:engelcentral}
 (ra)^{d_j}r\, v_j\, r(ar)^{d_j}.
\end{equation}
This remains true for a linear combination of tensors $r$: apply the Leibniz expansion on each such tensor, with the same designated central slot. Define
\[
 b_k=\sum_{j=1}^{s_k}2(d_j+1)b,\qquad
 r_k=F^{(1)}aF^{(2)}a\cdots aF^{(s_k)}.
\]
Then $r_k$ has length $b_k-1$ and $b\mid b_k$. The selected positions $P_k$ are the central slots of the displayed $F$ factors, namely
\[
 b\sum_{u<j}2(d_u+1)+(d_j+1)b\qquad(1\le j\le s_k).
\]
All are positive multiples of $b$ strictly less than $b_k$.

By induction and \eqref{eq:engelpadded}, each $L_{r_k}$ is a homogeneous noncommutative polynomial of degree $b_k-1$ in the five generators \eqref{eq:engelops}. Indeed $L_{F_0}=L_rL_aL_r$ has degree $2(b-1)+1$, and \eqref{eq:engelpadded} preceded and followed by $L_r$ gives each next $L_{F_m}$, adding $2(b-1)+2=2b$ to the operator word length. Concatenation with the separator letters $a$ adds one each. The base case is $L_{r_0}=L_a$.

\subsection{A locally nilpotent quotient retaining the blocks}

For each $k\ge1$ let $Z_k\subset V^{\otimes(b_k-1)}$ be the kernel of the map that takes the exterior product of the factors at the $s_k$ positions in $P_k$, in increasing order, leaving all other slots unchanged. Exterior products are alternating in every characteristic. Form the tensor-length graded subspace
\[
 U_k=\sum_{m\ge0} V^{\otimes m b_k}Z_kT^1\subset T.
\]
It is a right ideal. It is stable under each $D_h$: on each tensor power $D_h$ is the sum of the action of $h$ in individual factors; the exterior product intertwines this with the induced derivation on the exterior power, so preserves its kernel. The remaining factors and all tensor lengths are preserved as needed.

Let $J_k$ be the two-sided ideal of $T$ generated by the images of $V_{\le k}^{\otimes 2b_k}$ under every finite word of the derivations $D_h$, including the empty word, and set $J=\sum_{k\ge1}J_k$. Each $J_k$ is stable under every $D_h$ by Leibniz. We claim
\begin{equation}\label{eq:engelcontainment}
 J_k\subseteq U_k.
\end{equation}
Consider a tensor with an arbitrary prefix of length $t$, followed by $2b_k$ factors from $V_{\le k}$, then any suffix. Choose $m=\lceil t/b_k\rceil$. The aligned positions from $mb_k+1$ to $mb_k+b_k-1$ are entirely among the $2b_k$ low-degree factors, since their first position exceeds $t$ and their last is at most $t+2b_k$. All selected slots of this aligned block lie in $V_{\le k}$; taking the exterior product of $s_k=1+\dim V_{\le k}$ such factors gives zero. Thus this tensor is in $U_k$. By linearity the same holds for arbitrary prefix and suffix tensors and elements of $V_{\le k}^{\otimes2b_k}$. Now apply derivations: induct on the number of derivatives of the middle word. Applying $D_h$ to the full expression stays in $U_k$, and subtracting the two Leibniz terms differentiating its prefix and suffix leaves the desired differentiated middle word in $U_k$ by induction. This proves \eqref{eq:engelcontainment}. Each $J_k$ is homogeneous in tensor length and has no component in length less than $2b_k$.

Set $R=T/J$ and denote the unitization by $R^1$. The algebra $R$ is locally nilpotent. For any finite subset choose lifts in $T$ written as finite linear combinations of nonempty tensors. All their finitely many vector factors lie in $V_{\le k}$ for some $k$. Products of $2b_k$ of these lifts are sums of tensors of length at least $2b_k$ whose factors are all in $V_{\le k}$; they belong to $J_k$ by its defining length-$2b_k$ generators. Thus the finite subset generates a nilpotent algebra. The $D_h$ descend to derivations on $R^1$ and remain nilpotent.

\begin{lemma}\label{lem:engelblocks}
The image of $r_k$ in $R$ is nonzero for every $k$. In particular the five operators \eqref{eq:engelops}, descended to $R^1$, generate a nonnilpotent associative algebra.
\end{lemma}
\begin{proof}
We prove by induction that $r_k\notin\sum_{i=1}^k U_i$. For $k=0$ this says $a\ne0$ in $V$. Suppose it holds for $k-1$, and write $b=b_{k-1}$, $r=r_{k-1}$. Let
\[
 Q=V^{\otimes(b-1)}\big/
   \left(V^{\otimes(b-1)}\cap\sum_{i<k}U_i\right),
 \qquad \pi:V^{\otimes(b-1)}\longrightarrow Q.
\]
By induction $\pi(r)\ne0$. Partition the positions in $V^{\otimes(b_k-1)}$ into blocks of length $b-1$ starting at $mb+1$, separated by single positions at the positive multiples of $b$. Apply $\pi$ to each such block, leaving the separators unchanged. This kills $U_i$ for $i<k$ in tensor length $b_k-1$: since $b_i\mid b$, any aligned length-$(b_i-1)$ relation block starting at $mb_i+1$ lies entirely within an old length-$(b-1)$ block, missing every separator multiple of $b$. Its relative prefix length within that old block is a multiple of $b_i$, so it is a relation for the quotient $\pi$ there.

On the selected separator slots $P_k$, also apply the signed sum over all permutations of these factors, and then project the $j$th selected slot to $V_{d_j}$. The signed sum is alternating, even in characteristic two: when two input factors agree, terms pair by interchanging these factors with opposite signs, and cancel. Thus it factors through their exterior product; no division by a factorial is used. The composite map, including all the quotients $\pi$ on old blocks, kills $U_k$ in the indicated tensor length, since the only full aligned length-$(b_k-1)$ relation block there is the entire tensor, so this component of $U_k$ equals $Z_k$. It also kills the earlier $U_i$ because permutations of the separator slots commute with the quotients on the old blocks.

Evaluate the composite map on $r_k$. Each selected slot $j$ originally has degree at most $d_j$. After a permutation, in order for the projections to survive, the source assigned to target $j$ must have maximum possible degree at least $d_j$. Since the $d_j$ are distinct and increasing, only the identity permutation is possible: the largest target requires the largest source, and proceed downwards. By \eqref{eq:engelcentral}, the surviving term has $\pi(r)$ in every old block, $v_j$ in each selected separator slot, and $a$ in every other separator slot. These factors are nonzero. Their tensor product is therefore nonzero. This proves the induction.

By \eqref{eq:engelcontainment}, $J_i\subseteq U_i$ for $i\le k$, while $J_i$ for $i>k$ has minimum length $2b_i>b_k-1$. Thus $r_k\notin J$ for every $k$. The five operators preserve $J$ and descend to $R^1$. Their homogeneous polynomial of degree $b_k-1$ giving $L_{r_k}$ remains nonzero because its value on the unit of $R^1$ is the nonzero image of $r_k$. Since $b_k$ grows without bound, the algebra generated by those five operators is not nilpotent.
\end{proof}

\subsection{The Engel Lie algebra}

Regard $M=R^1$ as an abelian Lie algebra. The commutator Lie algebra $R^-$ and $H$ form a semidirect product $R^-\rtimes H$, by the derivation action on $R$. It acts on $M$ by
\[
 (r,h)\longmapsto L_r+D_h,
\]
because $[L_r,L_s]=L_{[r,s]}$, $[D_h,L_r]=L_{D_h(r)}$ and $[D_h,D_g]=D_{[h,g]}$. Form
\[
 \widetilde A=(R^-\rtimes H)\ltimes M,qquad
 I=R^-\ltimes M\triangleleft\widetilde A.
\]
The ideal $I$ is locally nilpotent. Indeed, take finitely many generators from $I$ whose $R$-components lie in a nilpotent associative subalgebra $R_0\subset R$ of index $c$. Expand any bracket word in their $R$ and $M$ components. Terms with no $M$ leaf are associative linear combinations of products in $R_0$, vanishing at length at least $c$. Terms with at least two $M$ leaves vanish, since $M$ is abelian and brackets involving an $M$ component stay in $M$. With exactly one such leaf, each branch joining it is a bracket word in the $R$-components, acting on $M$ by left multiplication. The resulting term is a combination of products of length $n-1$ in $R_0$ applied to an $M$ leaf, where $n$ is the full bracket length. These vanish for $n\ge c+1$. Hence the finite list generates a nilpotent Lie algebra.

We next prove the Engel condition on $\widetilde A$. Fix $(r,h,m_0)\in\widetilde A$ and put $D=D_h$, with $D^e=0$ for some $e\ge1$. In $R$, the elements $D^j(r)$, $0\le j<e$, generate a nilpotent associative subalgebra $N$ of some index $c$, by local nilpotence. This algebra is invariant under $D$ by the derivation rule. The adjoint of $(r,h,m_0)$ on the invariant filtration
\[
 0\subset M\subset I\subset\widetilde A
\]
induces $D+L_r$ on $M$, $D+L_r-\mathcal R_r$ on $I/M=R^-$ (here $\mathcal R_r$ denotes associative right multiplication on $R$), and $\operatorname{ad}h$ on $\widetilde A/I=H$.

Both operators involving $D$ are nilpotent. To see this, expand any power, and move all $D$ factors to the right, using
\[
 DL_x=L_xD+L_{D(x)},\qquad
 D\mathcal R_x=\mathcal R_xD+\mathcal R_{D(x)}.
\]
The result is a sum of words with $t$ multiplication operators by elements $D^j(r)$ ($0\le j<e$), followed by $D^u$. The original word length equals $t+u+\sum j$, because each commutation rule preserves this count. For a nonzero resulting word one has $u<e$, and at most $c-1$ multipliers of each type: associative left and right multiplications commute with each other, and $c$ same-side factors in $N$ give zero. Hence $t\le2(c-1)$ and the original length is at most $2e(c-1)+e-1$. Every larger power vanishes; this also bounds the one-type case on $M$. The quotient operator on $H$ is nilpotent by its construction. Thus each of the three induced operators in the filtration is nilpotent, so their three indices added together bound the nilpotence index of the original adjoint. This proves $\widetilde A$ is Engel.

Finally let $A$ be its Lie subalgebra generated by
\[
 (a,0,0),\qquad (0,h_1,0),\qquad(0,h_2,0),\qquad(0,0,1_{R^1}).
\]
Write $a$ also for the first of these elements. The algebra $A$ is Engel, and $I\cap A$ is a locally nilpotent ideal containing $a$, so $a\in L(A)$. The ideal $M_0=M\cap A$ contains $1_{R^1}$ and is preserved by all multiplication operators of $A$. On $M_0$ right Lie multiplication by $a$ restricts to $-L_a$, and right multiplication by the second and third generators restricts to $-D_i$. Therefore the two-sided ideal of $A^*$ generated by $R_a$, upon restriction to $M_0$, contains the five operators \eqref{eq:engelops} restricted to this space, up to signs. They still generate a nonnilpotent algebra: the polynomial of degree $b_k-1$ producing $L_{r_k}$, evaluated on $1_{R^1}\in M_0$, gives the nonzero image of $r_k$ by Lemma~\ref{lem:engelblocks}. If $R_a\in L(A^*)$ this ideal would be locally nilpotent; the subalgebra generated by any five preimages would then be nilpotent, as would its restriction to $M_0$. This contradiction proves $R_a\notin L(A^*)$, completing Theorem~\ref{thm:engelradical}.

\section[Polynomial identities of right multiplication algebras]{Polynomial identities of right multiplication algebras}
\label{sec:D1131}

For an algebra $C$, write $R_c$ for right multiplication by $c\in C$
and $R(C)$ for the associative algebra generated by these operators. We
use right operator notation: $vR_c=vc$ and $v(R_cR_d)=(vc)d$. In
1974, Slin'ko and Shestakov \cite[Section~2.5, Question~4]{D1131SS}
asked whether right multiplication algebras and universal algebras of
right representations of alternative PI-algebras are PI. Shestakov
\cite[Section~2, Theorem~2.1]{D1131Sh} established the assertion for
finitely generated alternative PI-algebras.

\begin{theorem}\label{thm:D1131}
There is a commutative alternative algebra $A$ over an infinite field
of characteristic $3$ such that $a^3=0$ for every $a\in A$, whereas
$R(A)$ satisfies no nonzero associative polynomial identity.
There is also a unital commutative alternative algebra with non-PI
right multiplication algebra. In both cases the universal associative
algebra for right representations in the alternative variety is not PI.
\end{theorem}

\begin{proof}
Let $k=\mathbb F_3(t)$. For finite subsets $S,T$ of the positive integers
define
\[
  \epsilon(S,T)=(-1)^{|\{(s,t')\in S\times T:s>t'\}|}.
\]
We use the multiplication table in Pchelintsev
\cite[Section~3]{D1131Pch}. Let $B$ have $k$-basis
$e_{a,S}$, indexed by $a\in k$ and finite subsets $S$ of the positive
integers. The element $a$ in this notation is an index. Define the product
bilinearly by
\begin{equation}\label{eq:D1131mult}
e_{a,S}e_{b,T}=
\begin{cases}
0,&S\cap T\ne\varnothing,\\
\epsilon(S,T)e_{a+b,S\cup T},
 & S\cap T=\varnothing,\quad |S||T|\text{ even},\\
\epsilon(S,T)(a-b)e_{a+b-1,S\cup T},
 & S\cap T=\varnothing,\quad |S||T|\text{ odd}.
\end{cases}
\end{equation}
The element $e_{0,\varnothing}$ is a unit.
For disjoint $S,T$ one has
$\epsilon(T,S)=(-1)^{|S||T|}\epsilon(S,T)$; the scalar in the third
line of \eqref{eq:D1131mult} also changes sign when $a,b$ are interchanged.
Thus $B$ is commutative.

Put $(x,y,z)=(xy)z-x(yz)$. For three basis elements
$e_{a,S},e_{b,T},e_{c,U}$ the associator is zero if the supports are
not pairwise disjoint: both bracketed products then vanish.
Suppose the supports are pairwise disjoint and write
\[
\epsilon(S,T,U)=\epsilon(S,T)\epsilon(S\cup T,U)
                =\epsilon(T,U)\epsilon(S,T\cup U).
\]
If at most one of $S,T,U$ has odd cardinality, the two bracketings in
the associator agree. In the other cases let $p,q,r$ be the parities of $|S|,|T|,|U|$,
respectively. Factoring out
\[
  \epsilon(S,T,U)e_{a+b+c-1,S\cup T\cup U}
\]
from the associator gives the following scalar by \eqref{eq:D1131mult}:
\[
\begin{array}{c|l}
(p,q,r)&\text{coefficient}\\ \hline
(0,1,1)&(a+b-c)-(b-c)=a,\\
(1,0,1)&(a+b-c)-(a-b-c)=-b,\\
(1,1,0)&(a-b)-(a-b-c)=c,\\
(1,1,1)&(a-b)-(b-c)=a+b+c .
\end{array}
\]
Here we used $\operatorname{char}k=3$. Interchanging adjacent supports
of respective parities $i,j$ changes the exterior sign by $(-1)^{ij}$.
In the cases with exactly two odd supports the displayed coefficient
changes sign precisely when the even support is moved across an odd
one; in the all-odd case the coefficient is symmetric. Hence the
associator changes sign under either adjacent transposition. By
trilinearity and $2\ne0$ in $k$, we obtain
$(x,x,y)=(x,y,y)=0$ for all $x,y\in B$. This proves alternativity.

Let $A$ be the span of the basis elements with nonempty support.
Formula \eqref{eq:D1131mult} makes $A$ an ideal of $B$. Each of its basis elements has
square zero. In a commutative alternative algebra,
$(x^2)y=x(xy)$ and $(y^2)x=y(xy)$, so expansion gives
$(x+y)^3=x^3+y^3$ in characteristic $3$.
It follows by induction on the number of terms that every element of
$A$ cubes to zero.

We now prove that $R(A)$ is not PI. Let $S$ be even with nonempty
support, and let $i<j$ be indices outside $S$. For $b,c\in k$,
applications of \eqref{eq:D1131mult} yield
\begin{equation}\label{eq:D1131pair}
e_{a,S}R_{e_{b,\{i\}}}R_{e_{c,\{j\}}}
 =\epsilon(S,\{i,j\})(a+b-c)
   e_{a+b+c-1,S\cup\{i,j\}}.
\end{equation}
For arbitrary $\delta,h\in k$, the choices
$b=(\delta+1+h)/2$ and $c=(\delta+1-h)/2$ give the factor $a+h$
and the shift $a\mapsto a+\delta$ in \eqref{eq:D1131pair}.
Let $I=\{i_1<\cdots<i_{2m}\}$ be a block of consecutive indices
disjoint from $S$. Apply \eqref{eq:D1131pair} to successive pairs in $I$, taking the
first $m-1$ shifts to be zero and the last shift to be $\delta$.
For any split polynomial $P(X)=\lambda\prod_{\ell=1}^{m}(X+h_\ell)$
we thereby obtain an operator $T\in R(A)$ such that
\begin{equation}\label{eq:D1131shift}
e_{a,S}T=\epsilon(S,I)P(a)e_{a+\delta,S\cup I}
\end{equation}
on every even-support state disjoint from $I$. The signs multiply to
$\epsilon(S,I)$ because the pairs inside $I$ are used in increasing
order; the scalar $\lambda$ is included by multiplying the operator
by $\lambda$.

Consider a nonzero multilinear associative polynomial
\[
F(X_1,\ldots,X_n)=
\sum_{\sigma\in\mathfrak S_n} c_\sigma
X_{\sigma(1)}\cdots X_{\sigma(n)}
\]
of degree one in every variable. Choose $\sigma_0$ with
$c_{\sigma_0}\ne0$ and choose distinct $a_0,\ldots,a_n\in k$.
For each variable $X_i$ choose a block $I_i$ of $2n$ consecutive
indices, with the blocks pairwise disjoint and all their indices
greater than $2$. For $1\le r\le n$, form the degree-$n$ polynomial
\[
P_r(X)=\prod_{\substack{0\le j\le n\\j\ne r-1}}
       \frac{X-a_j}{a_{r-1}-a_j}.
\]
Choose the operator $T_{\sigma_0(r)}$ from \eqref{eq:D1131shift} with polynomial $P_r$,
block $I_{\sigma_0(r)}$, and shift $a_r-a_{r-1}$. Start with
$e_{a_0,\{1,2\}}$. At every step the support is the union of
$\{1,2\}$ and previously used blocks. Each unused block has exterior
sign $+1$ against this support, since each earlier block is either
entirely before it or entirely after it, and two even cardinalities
have even product.

Since $P_r(a_{r-1})=1$ and $P_r(a_j)=0$ for $j\ne r-1$, the only
nonzero first step is $T_{\sigma_0(1)}$, which changes the label from
$a_0$ to $a_1$. Repeating this argument at $a_1,\ldots,a_{n-1}$,
the only nonzero permutation word is the one indexed by $\sigma_0$.
Consequently
\[
e_{a_0,\{1,2\}} F(T_1,\ldots,T_n)
 =c_{\sigma_0}\,e_{a_n,\{1,2\}\cup I_1\cup\cdots\cup I_n}\ne0.
\]
Thus $R(A)$ has no nonzero multilinear polynomial identity.

Over the infinite field $k$, a nonzero associative polynomial identity
would have a nonzero multihomogeneous component that is itself an
identity, by substituting scalar multiples for its variables and
comparing coefficients. Fully polarize that component, replacing
each variable of degree $d$ by $\sum_{i=1}^d t_iY_i$ with distinct
scalar parameters $t_i$, and take the coefficient of the product of
all the parameters. This gives a multilinear identity. It is nonzero:
each word of the original polynomial produces distinct words in
which its occurrences have been labeled separately, and forgetting
the labels recovers the original word. Hence different original words
cannot contribute to the same labeled word. No division by a
factorial is involved. The preceding evaluation rules out the
resulting nonzero multilinear identity.

The right multiplication operators of elements of $A$ also act on
$B$ and preserve $A$. Restriction of the algebra they generate on
$B$ to $A$ maps it onto $R(A)$. Thus $R(B)$ cannot be PI either.

Finally, the regular action of an alternative algebra $C$ on itself
is a right representation in the alternative variety. Equivalently,
the regular bimodule yields the alternative split-null extension
$C\otimes_k k[\eta]/(\eta^2)$, since extension of scalars preserves
the alternating associator identity. The universal associative
algebra for right representations in the alternative variety therefore maps onto
$R(C)$ by sending each universal right operator to $R_c$.
An identity passes to homomorphic images, so for $C=A$ and $C=B$
these universal algebras are not PI. Since commutativity is an
identity of these algebras $C$, and the polynomial $xy-yx$ is nonzero in the free associative algebra,
they satisfy the essential PI condition of the question.
\end{proof}

\begin{remark}
The existential negative answer also follows from Pchelintsev's prime
commutative alternative algebra $C$ with $x^3=0$
\cite[Theorem~6]{D1131Pch}. Here the ground field $k$ has characteristic three.
The map $c\mapsto R_c$ is injective, since its kernel is the annihilator
of the prime algebra $C$. Its image $S$ is a subalgebra of the Jordan
algebra of $R(C)$ with product $(u,v)\mapsto(uv+vu)/2$, since
$2R_{cd}=R_cR_d+R_dR_c$. Also $R_c^3=0$.
Suppose $R(C)$ were PI. Then its unitization $E=k1+R(C)$ is PI:
substituting commutators in disjoint pairs of variables into a nonzero
associative identity of $R(C)$ gives a nonzero identity of $E$,
since a distinct leading word in commutator blocks detects each
word of the original identity.
Choose a two-sided ideal $M$ of $E$ maximal subject to $M\cap S=0$ and
pass to the quotient $Q=E/M$; existence follows by taking unions of
chains. Now $S$ embeds in $Q$, and each nonzero ideal of $Q$
meets $S$ nontrivially.
If an ideal $I$ of $Q$ has $I^2=0$, then $I\cap S$ is a
square-zero Jordan ideal, which is impossible unless $I=0$
by primeness of $C$. For ideals $I,J$ with $IJ=0$ we also
have $(JI)^2=0$, hence $JI=0$. If both ideals were nonzero,
the nonzero Jordan ideals $I\cap S$ and $J\cap S$ would have
zero product. Thus $Q$ is prime.
Posner's theorem \cite{Posner1960} embeds the prime PI algebra $Q$
in a finite-dimensional central simple algebra over a field.
In its regular representation the image of $S$ is a weakly closed
set of nilpotent operators: the sum $R_cR_d+R_dR_c$ lies in $S$.
Jacobson's theorem \cite[Chapter~II, Section~2, Theorem~1]{Jacobson1962}
implies that the nonunital associative algebra over the center generated
by the image of $S$ is nilpotent. Its nonzero $k$-subalgebra generated by
$S$ is consequently a nilpotent ideal of $Q$, since $Q=k1+\langle S\rangle_k$,
contradicting primeness. This gives the earlier implication; the
direct proof above needs neither structure theorem.
\end{remark}

\section[Higher-order polynomial cosymmetries]{Higher-order polynomial cosymmetries}
\label{sec:kaptsov}

Let $P=\mathbb R[u_0,u_1,\ldots]$, where $D$ is the derivation defined by $D u_i=u_{i+1}$. For $h,g\in P$ write
\[
 h*g=\sum_{i\geq 0}\left(\frac{\partial h}{\partial u_i}D^i g+
       (-D)^i\left(h\frac{\partial g}{\partial u_i}\right)\right),
 \qquad H_g=\{h\in P:h*g=0\}.
\]
The order of a nonconstant polynomial is the largest index of a jet on which it depends. In the first question of Problem 2.47 of \cite[p.~35]{dn}, A.~V.~Kaptsov (recorded by 1982) asked whether the existence of an element $f\in H_g$ with order strictly greater than $\operatorname{ord}g>1$ implies $\dim_{\mathbb R}H_g=\infty$.

Sanders and Wang \cite[Theorem~11 and Remark~12]{D247SW} classified even-order cosymmetries of a seventh-order family. Their result implies a negative answer to Kaptsov's first question; the passage from even to arbitrary orders is explained below. We give a different family of examples of unbounded order, with a direct proof of finiteness of the full polynomial space.

\begin{theorem}\label{thm:kaptsov}
For each integer $s\geq 5$ congruent to $1$ modulo $4$, put $\ell=6s+1$ and
\[
 g=u_\ell+D^s(u_{s+1}^2)+u_1^3,\qquad f=Dg.
\]
Then $f*g=0$, $\operatorname{ord}f=\ell+1>\operatorname{ord}g=\ell>1$, and $\dim_{\mathbb R} H_g<\infty$.
\end{theorem}

For $s=5$ the two polynomials in the theorem are explicitly
\begin{align*}
g={}&u_{31}+2u_6u_{11}+10u_7u_{10}+20u_8u_9+u_1^3,\\
f={}&u_{32}+2u_6u_{12}+12u_7u_{11}+30u_8u_{10}
       +20u_9^2+3u_1^2u_2.
\end{align*}

\begin{proof}
For $h\in P$ denote its Fr\'echet derivative by
$h_* =\sum_i (\partial h/\partial u_i)D^i$. The formal adjoint of a differential operator sends $aD^i$ to $(-D)^i\circ a$ and reverses products. Coefficients in such products denote multiplication operators. Let $X_g$ be the derivation $X_g(h)=h_*(g)$. On each $u_i$, the compositions $X_gD$ and $DX_g$ both take the value $D^{i+1}g$, so they commute. The equation defining $H_g$ is
\[
 X_g(h)+g_*^\dagger(h)=0.
\]
Direct differentiation of $g$ gives
\[
 g_*=D^\ell+2D^s\circ u_{s+1}\circ D^{s+1}+3u_1^2D .
\]
Since $\ell$ and $s$ are odd,
\[
 Dg_*=D^{\ell+1}+2D^{s+1}\circ u_{s+1}\circ D^{s+1}
             +3D\circ u_1^2\circ D
\]
is self-adjoint. Therefore $g_*^\dagger D=-Dg_*$ and
\[
 (Dg)*g=X_g(Dg)+g_*^\dagger(Dg)=Dg_*g-Dg_*g=0 .
\]
The largest jet orders of the nonlinear terms of $g$ are at most $2s+1<\ell$, and those of their derivatives at most $2s+2<\ell+1$. This proves the asserted orders.

In the rest of the proof the equation $h*g=0$ is written as
\begin{equation}\label{eq:kap-basic}
 X_g(h)-D^\ell h-2D^{s+1}(u_{s+1}D^s h)-3D(u_1^2h)=0.
\end{equation}
Assign $u_i$ weight $i+3s-1$. The three summands of $g$ have weight $9s$, and each term of \eqref{eq:kap-basic} raises the weight of $h$ by $\ell$. Hence every cosymmetry is a finite sum of weight-homogeneous cosymmetries. Weight zero contributes none, since $1*g=-6u_1u_2$.

For a polynomial of ordinary degree $d$, associate to the monomial $u_{i_1}\cdots u_{i_d}$ the symmetric polynomial
\[
 \frac1{d!}\sum_{\pi\in S_d}
 \xi_{\pi(1)}^{i_1}\cdots\xi_{\pi(d)}^{i_d}.
\]
The monomials indexed by different multisets of exponents have disjoint supports after symmetrization. Thus this map is a linear isomorphism onto the symmetric polynomials in $d$ variables. The Leibniz rule shows that $D$ acts by multiplication by $\sum_j\xi_j$. The derivation $X_{u_\ell}$ acts by multiplication by $\sum_j\xi_j^\ell$. Consequently the part of \eqref{eq:kap-basic} that preserves ordinary degree, namely $X_{u_\ell}-D^\ell$, acts by multiplication by
\[
 G^{(d)}(\xi_1,\ldots,\xi_d)=
    \sum_{j=1}^d\xi_j^\ell-
       \left(\sum_{j=1}^d\xi_j\right)^\ell .
\]
For every $d\geq2$, this polynomial is nonzero, as its value at $(1,\ldots,1)$ is $d-d^\ell$. Multiplication by it is therefore injective. Every other term of \eqref{eq:kap-basic} raises ordinary degree by one or two. It follows that a nonzero weight-homogeneous cosymmetry of positive weight has lowest ordinary degree one. Its linear part is a nonzero multiple of a unique $u_n$, because the weights of the $u_i$ are distinct. Normalize that coefficient to one. The same argument applied to a difference shows that at most one normalized cosymmetry exists for each $n$. Every nonlinear monomial of this weight has jet indices strictly less than $n$, since each factor has weight at least $3s-1>0$. Thus it suffices to exclude sufficiently large $n$.

Suppose $n\geq1$ and put $m=n-1$. In two variables let
\[
 G(x,y)=x^\ell+y^\ell-(x+y)^\ell,
\]
and let $A(x,y)$ be the symbol of the degree-two part of the normalized cosymmetry. Applying the degree-two part of \eqref{eq:kap-basic} to its linear term gives
\begin{equation}\label{eq:kap-two}
 G(x,y)A(x,y)+(xy(x+y))^{s+1}
                \big((x+y)^m-x^m-y^m\big)=0.
\end{equation}
Indeed, the contribution of $X_{D^s(u_{s+1}^2)}u_n$ has symbol
$(xy)^{s+1}(x+y)^{n+s}$. The contribution of
$-2D^{s+1}(u_{s+1}D^su_n)$ has symbol
$-(x+y)^{s+1}(x^{s+1}y^{s+n}+y^{s+1}x^{s+n})$.
Factoring their sum yields \eqref{eq:kap-two}.

Write $S=x+y+z$ and denote cyclic summation over $(x,y,z)$ by $\sum_{\rm cyc}$. Let $B(x,y,z)$ be the symbol of the cubic part of the cosymmetry. The degree-three equation is
\begin{equation}\label{eq:kap-three}
 G^{(3)}(x,y,z)B(x,y,z)+N(x,y,z)=0,
\end{equation}
where
\begin{align}
N={}&xyzS\big(S^m-x^m-y^m-z^m\big)\notag\\
 &+\frac23\sum_{\rm cyc}\left[
 x^{s+1}y^{s+1}(x+y)^s A(x+y,z)
 -S^{s+1}z^{s+1}(x+y)^s A(x,y)\right].
 \label{eq:kap-n}
\end{align}
To obtain the first line, the two terms $X_{u_1^3}u_n$ and
$-3D(u_1^2u_n)$ have symbols $xyzS^n$ and
$-S(xy z^n+xz y^n+yz x^n)$, respectively. For a quadratic monomial $u_i u_j$, the action of $X_{D^s(u_{s+1}^2)}$ replaces either factor by $D^{i+s}(u_{s+1}^2)$ or $D^{j+s}(u_{s+1}^2)$. In symbols the replacement uses $(xy)^{s+1}(x+y)^s$, with the original symbol argument replaced by $x+y$. Averaging over the three choices of the unchanged symbol $z$ gives the factor $2/3$ and the first cyclic term. Finally $-2D^{s+1}(u_{s+1}D^s h_2)$, where $h_2$ is the quadratic part, has symbol
$-(2/3)S^{s+1}\sum_{\rm cyc}z^{s+1}(x+y)^s A(x,y)$.
This accounts for every term of degree three.

At a point where $G^{(3)}(x,y,z)=0$ and the pair denominators are nonzero, we have $G(x+y,z)=-G(x,y)$. Substituting the expression for $A$ from \eqref{eq:kap-two} into \eqref{eq:kap-n}, both cyclic contributions for the pair $(x,y)$ have the common coefficient
\[
 \frac{2(xyzS)^{s+1}(x+y)^{2s+1}}{3G(x,y)}.
\]
Their respective remaining factors are $S^m-(x+y)^m-z^m$ and
$(x+y)^m-x^m-y^m$. Therefore
\begin{equation}\label{eq:kap-factor}
 N=xyzS\left(1+\frac23(xyzS)^s
      \sum_{\rm cyc}\frac{(x+y)^{2s+1}}{G(x,y)}\right)
                  \big(S^m-x^m-y^m-z^m\big).
\end{equation}

We now exhibit one point where the first two factors do not vanish and $S$ has strictly largest modulus. Since $\ell\equiv7\pmod8$, let $w\in(0,1)$ be the solution of
\[
 (1+w)^\ell+(1-w)^\ell=2^{(\ell+1)/2}.
\]
The left side is continuous, increases strictly from $2$ to $2^\ell$, and the right side lies between these two values. Moreover
\begin{equation}\label{eq:kap-w}
 \sqrt2-1<w<\tfrac12.
\end{equation}
At $\sqrt2-1$ the left side is
$2^{\ell/2}+(2-\sqrt2)^\ell<2^{\ell/2}+1<2^{(\ell+1)/2}$.
The final inequality holds since $\ell\geq31$ and
$(\sqrt2-1)2^{\ell/2}>1$. At $1/2$ the left side exceeds
$(3/2)^\ell>2^{(\ell+1)/2}$, the latter inequality following from
$(9/8)^\ell\geq1+\ell/8>2$. Define
\[
 x=\frac{1+i}{2},\qquad y=\frac{1-i}{2},
 \qquad z=\frac{w-1}{2},\qquad S=\frac{1+w}{2}.
\]
Because $(1+i)^\ell+(1-i)^\ell=2^{(\ell+1)/2}$ for
$\ell\equiv7\pmod8$, the defining equation for $w$ gives
$G^{(3)}(x,y,z)=0$. Also $xyzS\ne0$.

Here
\[
 G(x,y)=2^{-(\ell-1)/2}-1,\qquad |G(x,y)|>\tfrac12.
\]
By \eqref{eq:kap-w}, $|z|<3/10$, $S<3/4$, $|x|=|y|=1/\sqrt2$, and
$|x+z|=|y+z|=\sqrt{1+w^2}/2<\sqrt5/4<3/5$. In particular
$|z|/|x|<1/2$ and $|x+z|/|x|<4/5$. The reverse triangle inequality gives
\[
 |G(x,z)|\geq |x|^\ell-|z|^\ell-|x+z|^\ell
 >|x|^\ell\left(1-2^{-\ell}-(4/5)^\ell\right)
 >\tfrac12|x|^\ell,
\]
where $2^{-4}+(4/5)^4<1/2$. The same bound holds for $G(y,z)$. All other pair denominators used above are their negatives by
$G^{(3)}(x,y,z)=0$.

Since $|xyzS|<9/80<1/8$ and $\ell=6s+1$, the absolute value of the correction in parentheses in \eqref{eq:kap-factor} satisfies
\begin{align*}
 \left|\frac23(xyzS)^s
      \sum_{\rm cyc}\frac{(x+y)^{2s+1}}{G(x,y)}\right|
 &<\frac23\left(\frac2{8^s}+
       \frac{2\cdot2^{1+\ell/2}}{8^s}(3/5)^{2s+1}\right)\\
 &<\frac23\left(\frac2{8^s}+6(3/5)^{2s+1}\right)<1 .
\end{align*}
Indeed $2^{1+\ell/2}/8^s=2\sqrt2<3$, and $s\geq5$ gives
$2/8^s<1/100$ and $6(3/5)^{2s+1}\leq486/625<4/5$.
The parenthetical factor is nonzero.

Finally $S>1/\sqrt2$ by \eqref{eq:kap-w}, and $S>|z|$. Let
$r=\max(|x|,|y|,|z|)/S<1$. For sufficiently large $m$ we have
$3r^m<1$, so
\[
 |x^m+y^m+z^m|\leq3r^m S^m<S^m .
\]
Thus \eqref{eq:kap-factor} is nonzero, contrary to \eqref{eq:kap-three}
at our point with $G^{(3)}=0$. No normalized cosymmetry can have sufficiently large $n$. Each remaining $n$ contributes at most one dimension, so $H_g$ is finite-dimensional.
\end{proof}

\begin{remark}
For the seventh-order example of Sanders and Wang, take
$g_0=u_7+u_2u_3+u_1^3$. Their classification
\cite[Theorem~11, Remark~12]{D247SW} gives the two normalized homogeneous cosymmetries of even order, $u_2$ and $Dg_0$. To see why this also bounds the whole space, define the Euler derivative
$E(p)=\sum_i(-D)^i(\partial p/\partial u_i)$. The identities
$E(Dp)=0$ and
\[
 E(X_{g_0}p)=X_{g_0}E(p)+g_{0*}^\dagger E(p)
\]
follow from the product rule and integration by parts: for the second, introduce independent variation jets $v_i$ with $Dv_i=v_{i+1}$ and $X_{g_0}(v_i)=0$. The first variation of $X_{g_0}p$ is
$X_{g_0}(p_*(v))+p_*(g_{0*}(v))$, and reducing each term modulo the image of $D$ gives the displayed equality after taking the Euler derivative in $v$. The first follows by summing
$\partial_i Dp=D(\partial_i p)+\partial_{i-1}p$ with the second summand zero when $i=0$.
If $h\in H_{g_0}$ then $X_{g_0}(h u_1)=h g_{0*}(u_1)-u_1 g_{0*}^\dagger h$
is in the image of $D$ by integration by parts, so $E(h u_1)=h_*^\dagger u_1-Dh$ is a cosymmetry. With weights $\operatorname{wt}(u_i)=i+2$ the lowest-degree argument above applies to $g_0$ as well. For a normalized weight-homogeneous $h$ of odd order $n$ this Euler derivative has linear term $-2u_{n+1}$ and weight $n+3$; hence its order is $n+1$. The even-order bound of eight therefore bounds the odd orders too. The seventh-order example already gives a negative answer to the first question, whereas Theorem~\ref{thm:kaptsov} supplies examples of unbounded order.
\end{remark}

\section[Subalgebras containing ideals with nil quotient]{Subalgebras containing ideals with nil quotient}
\label{sec:kolotovnil}

In Problem 2.50 of \cite[p.~35]{dn}, A.~T.~Kolotov (recorded by 1982) asked whether a finitely generated subalgebra $A$ of a free associative algebra $F$ of finite rank has finite codimension whenever $A$ contains an ideal $I$ of $F$ and $F/I$ is nil. Here algebras are taken without an identity element; in the unital case a nil quotient of $F$ is zero. A nil algebra is one in which every element is nilpotent.

The existence of finitely generated infinite-dimensional nil algebras was established by Golod \cite{D250Golod}. The construction below uses the additional finite and homogeneous presentation available in the recent periodic-group work of OpenAI \cite{D250OAI,D250LeanCoeff}. The algebraic passage from that presentation to a subalgebra of infinite codimension is as follows.

\begin{theorem}\label{thm:kolotovnil}
There exist a finite-rank free associative algebra $F$ over $\mathbb F_2$, a finitely generated subalgebra $A\subset F$, and an ideal $I\subseteq A$ of $F$ such that $F/I$ is nil and $\dim_{\mathbb F_2}(F/A)=\infty$.
\end{theorem}

\begin{lemma}\label{lem:kolotovinput}
There is a finite alphabet $X$ and a finite set of homogeneous polynomials of positive word length in $\mathbb F_2\langle X\rangle$ generating an ideal $J$ such that the quotient of the unital free algebra is infinite-dimensional and its augmentation ideal is nil.
\end{lemma}

\begin{proof}
We use the concrete algebra in the Lean proof library accompanying \cite{D250OAI}, at the repository revision specified in \cite{D250LeanCoeff,D250LeanWord,D250LeanMatrix}. Its finite alphabet is \texttt{Codec.Raw height}, where \texttt{height} is the threshold of the machine defined with parameter
\[
 10(10000+1)(10+1)+1.
\]
In \cite{D250LeanWord}, \texttt{WordAlgebra.Polynomial} is the monoid algebra of the free monoid on the alphabet. A table defines two sets of relations, namely the differences of replacement words and single zero words. The table's ideal is their two-sided ideal span, and the algebra of the table is the corresponding quotient. The concrete algebra $R$ is defined as \texttt{ConcreteSource.R} in \cite{D250LeanCoeff}, over \texttt{ZMod 2}.

The declarations \texttt{table\_homogeneous} and
\texttt{table\_zero\_nonempty} show that replacement words have equal length and that no zero word is empty. An empty-word replacement contributes the zero polynomial, so every nonzero defining relation has positive degree. The declaration \texttt{finite\_algebraTable\_relations} proves that the relator set is finite, using the finite set of words of length at most two. Consequently the algebra $R$ has a finite homogeneous presentation as asserted.

The concrete instance \texttt{ring\_infinite} proves that the carrier of $R$ is infinite. Since the ground field has two elements, $R$ is infinite-dimensional. The map \texttt{ConcreteSource.augmentation} sends every nonempty word to zero and the empty word to one. The theorem \texttt{ConcreteSource.}\allowbreak\texttt{matrix\_nil\_kernel} in \cite{D250LeanCoeff} proves the property \texttt{MatrixNilKernel} defined in \cite{D250LeanMatrix}: for every size, a matrix whose entries lie in the kernel of the augmentation is nilpotent. Taking matrices of size one gives nilpotence of each individual element of that kernel.

The matrix-kernel theorem is also used in the periodic-group proof in \cite{D250LeanTorsion}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kolotovnil}]
Put $k=\mathbb F_2$. Let $X$ and $r_1,\ldots,r_t$ be a finite alphabet and the nonzero homogeneous relators from Lemma~\ref{lem:kolotovinput}. Let $U=k\langle X\rangle$ denote the unital free algebra and let $F=U_+$ be the nonunital free algebra spanned by all nonempty words in $X$. Denote by $I$ the ideal of $F$ generated by $r_1,\ldots,r_t$. Every element of $I$ is a linear combination of $ur_jv$, where $u$ and $v$ are words permitted to be empty. The two-sided ideal $J$ generated by the same relators in $U$ has the identical spanning set. Hence $J=I\subset F$ and
\[
 R=U/J=k\oplus Q,\qquad Q=F/I.
\]
The quotient inherits the grading by word length. Its degree-zero part is $k$, so the augmentation kernel is exactly $Q$. By the lemma, $Q$ is nil and infinite-dimensional.

Let $F_{\rm ev}$ denote the span of positive words of even length. Set
\[
 A=F_{\rm ev}+I.
\]
The space $F_{\rm ev}$ is closed under multiplication and $I$ is a two-sided ideal of $F$, so $A$ is a subalgebra of $F$ containing $I$.

It is generated by the following finite set, with $e$ and $f$ ranging over the alphabet and the empty word:
\[
 \{xy:x,y\in X\}\;\cup\;
 \{e r_j f:1\leq j\leq t,\ e,f\in X\cup\{1\}\}.
\]
Here the symbol $1$ simply means that the corresponding outer factor is omitted. Any positive even word is a product of words of length two, so lies in the algebra generated by the first set. For a spanning term $ur_jv$ of $I$, factor $u=u_0e$ and $v=fv_0$ by removing the last or first letter when the corresponding word has odd length. Then $u_0$ and $v_0$ have even lengths, possibly zero. We have
\[
 ur_jv=u_0(e r_j f)v_0 .
\]
The middle factor belongs to the second set, and each nonempty outer factor is a product of words of length two. This proves finite generation of $A$.

Since $I$ is homogeneous, write $Q_{\rm ev}$ and $Q_{\rm odd}$ for the sums of its positive even and odd homogeneous components. The quotient map $F\to Q$ induces a vector space isomorphism
\[
 F/A\cong Q/Q_{\rm ev}\cong Q_{\rm odd}.
\]
Write $\bar x$ for the image in $Q$ of $x\in X$. Every positive even-length word splits into its first letter and an odd-length suffix. Consequently
\[
 Q_{\rm ev}=\sum_{x\in X}\bar xQ_{\rm odd}.
\]
If $Q_{\rm odd}$ were finite-dimensional, the right side would be finite-dimensional since $X$ is finite. The direct sum $Q_{\rm ev}\oplus Q_{\rm odd}=Q$ would then be finite-dimensional, a contradiction. Thus $Q_{\rm odd}$, and hence $F/A$, is infinite-dimensional.
\end{proof}

\section[Nonaxiomatizability of free subalgebras]{Nonaxiomatizability of free subalgebras}

Kolotov and L'vov asked whether freeness of a subalgebra of a free associative algebra is first-order axiomatizable relative to the ambient free algebra, over a fixed field \cite[Problem~2.52]{dn} (recorded by 1982). The language has the algebra operations, including scalar multiplication, and a unary predicate for the subalgebra. Bergman \cite{bergman1979chains} constructed free subalgebras whose union along a chain is not free. We use his four determinant formulas and their branching iteration (Lemma~6) to construct an elementary inclusion of pairs for which freeness of the distinguished subalgebra changes.

\begin{theorem}\label{thm:kolotov-lvov}
For every countable field $k$, the class of pairs $(F,A)$ in which $F$ is a free associative $k$-algebra and $A$ is a free subalgebra is not first-order axiomatizable relative to the class of pairs $(F,A)$ with $F$ free and $A$ a subalgebra. This holds for the unital and nonunital conventions.
\end{theorem}

We first work with unital $k$-algebras and unital subalgebras.

\begin{lemma}\label{lem:determinant-gadget}
In the free algebra $k\langle r,u,v,w\rangle$, the four elements
\[
 p=r(uv+1),\qquad q=r(uvw+u+w),\qquad
 b=wv+1,\qquad d=v
\]
freely generate a unital subalgebra, and $pb-qd=r$.
\end{lemma}

\begin{proof}
Expansion gives
\[
 pb-qd=r\bigl(uvwv+uv+wv+1-(uvwv+uv+wv)\bigr)=r.
\]
Let $P_0,Q_0,B_0,D_0$ be four noncommuting indeterminates in the algebra of formal noncommutative power series. Write
\[
 P=1+P_0,\quad Q=Q_0,\quad B=1+B_0,\quad D=1+D_0,
 \quad R=PB-QD.
\]
The series $D,R$ have constant coefficient $1$, and hence are invertible by geometric series (each coefficient of a fixed degree involves finitely many terms). Substitute
\[
 r\longmapsto R,\quad v\longmapsto D,\quad
 w\longmapsto (B-1)D^{-1},\quad
 u\longmapsto(R^{-1}P-1)D^{-1}.
\]
Then $p,b,d$ map to $P,B,D$, respectively. The identity $pb-qd=r$ implies that $q$ maps to $(PB-R)D^{-1}=Q$. Any polynomial relation on $p,q,b,d$ therefore induces a relation on $P,Q,B,D$. The latter freely generate an associative algebra, since translating three of the four free indeterminates by $1$ defines an automorphism of the free algebra on them. Thus the relation is zero.
\end{proof}

Let $\omega_1$ be the first uncountable ordinal and $S$ the set of nonzero countable limit ordinals. For every $\delta\in S$, choose a strictly increasing map
\[
 \eta_\delta:\mathbb N\longrightarrow\delta,\qquad
 \sup_n\eta_\delta(n)=\delta .
\]
Here $\mathbb N=\{0,1,\ldots\}$. If $\delta<\delta'$, all but finitely many values of $\eta_{\delta'}$ exceed $\delta$, so the ranges of the two maps intersect in a finite set.

Let $T$ be the free monoid on the four letters $p,q,b,d$, with empty word $\varnothing$. Regard $T$ as a rooted tree with root $\varnothing$ and children $wp,wq,wb,wd$ at the node $w$. Choose a bijection $m:T\to\mathbb N$ by ordering words first by length and then lexicographically. In particular $m(wa)>m(w)$ for each letter $a$. Define the algebra $A$ by generators
\[
 x_\alpha\quad(\alpha<\omega_1),\qquad
 y_{\delta,w}\quad(\delta\in S,\ w\in T)
\]
where the $x_\alpha$ are called markers, with relations
\begin{equation}\label{eq:ladder-relations}
 y_{\delta,w}
 =x_{\eta_\delta(m(w))}
   +y_{\delta,wp}y_{\delta,wb}-y_{\delta,wq}y_{\delta,wd}
 \qquad(\delta\in S,\ w\in T).
\end{equation}

\begin{lemma}\label{lem:ladder-embedding}
The algebra $A$ embeds in a free associative algebra $F$ on
\[
 x_\alpha,\qquad y_{\delta,\varnothing},\qquad
 u_{\delta,w},v_{\delta,w},z_{\delta,w}
 \quad(\alpha<\omega_1,\ \delta\in S,\ w\in T).
\]
\end{lemma}

\begin{proof}
Use the displayed variables as free generators of $F$. Having defined $y_{\delta,w}$ in $F$, apply Lemma~\ref{lem:determinant-gadget} with
$r=y_{\delta,w}-x_{\eta_\delta(m(w))}$ and the fresh variables
$u_{\delta,w},v_{\delta,w},z_{\delta,w}$ in place of $u,v,w$. Name the resulting four elements $y_{\delta,wp},y_{\delta,wq},y_{\delta,wb},y_{\delta,wd}$ in that order. The determinant identity gives \eqref{eq:ladder-relations}; this defines a homomorphism $A\to F$.

For each $n\geq 0$ let $L_n$ be the free algebra on all $x_\alpha$ and the $y_{\delta,w}$ with $|w|=n$. Define $L_n\to L_{n+1}$ by fixing the $x_\alpha$ and sending each $y_{\delta,w}$ to the right-hand side of \eqref{eq:ladder-relations}. This map has a left inverse: for each set of four children send the $p$-child to $y_{\delta,w}-x_{\eta_\delta(m(w))}$, the $b$-child to $1$, and the other two children to $0$. The direct limit of these $L_n$ has precisely presentation \eqref{eq:ladder-relations}: every displayed generator occurs at a stage, and the relations are exactly the transition maps. It is therefore $A$.

We check by induction that the homomorphism $L_n\to F$ sending its generators to the recursively constructed elements is injective. This is immediate for $n=0$. At stage $n$, replace the freely generating family $y_{\delta,w}$, $|w|=n$, by
$y_{\delta,w}-x_{\eta_\delta(m(w))}$. This is an invertible change of generators, fixing the $x_\alpha$. Adjoining the unused triples of free variables at depth $n$ preserves freeness. Indeed, if $E$ is a unital subalgebra of a free algebra on a set of old variables, adjoining disjoint new variables gives the free product of $E$ and the free algebra on those variables. To see injectivity of this free product, take bases for the complements of $k$ in both factors, using the subspaces of polynomials with zero constant coefficient. Alternating products of basis elements from the two complements are linearly independent: ordinary free words with a prescribed pattern of alternating nonempty old and new blocks form the corresponding tensor-product space. Distinct patterns are disjoint, and independent bases in each block give independent tensors.

After adjoining the triples, our generators consist of the common $x_\alpha$ and disjoint blocks of four freely generating variables $r,u,v,z$, one block for each depth-$n$ state. Lemma~\ref{lem:determinant-gadget} replaces each of those blocks by four freely generating elements in the same block algebra. The same alternating-block argument, applied to any finite set of blocks, shows that all the new children together with the $x_\alpha$ freely generate a subalgebra. Consequently $L_{n+1}$ injects into $F$. By induction and the direct-limit description, $A\to F$ is injective.
\end{proof}

Identify $A$ with its image in $F$. For $\beta<\omega_1$, let $F_\beta$ be the free subalgebra on the ambient generators indexed by $\alpha<\beta$ or $\delta<\beta$. Define $A_\beta$ to be the subalgebra generated by $x_\alpha$, $\alpha<\beta$, and $y_{\delta,w}$, $\delta<\beta$. These are increasing continuous chains, with unions $F$ and $A$ respectively. Every marker for a tree indexed by $\delta<\beta$ has index less than $\beta$, so $A_\beta\subseteq F_\beta$.

\begin{lemma}\label{lem:countable-ladder}
For every $\beta<\omega_1$, we have $A\cap F_\beta=A_\beta$, and $A_\beta$ is a free algebra.
\end{lemma}

\begin{proof}
The endomorphism of $F$ that fixes the generators of $F_\beta$ and sends all other free generators to zero is a retraction $\pi_\beta:F\to F_\beta$. It fixes each generator of $A_\beta$. For an outer tree ($\delta\geq\beta$), its root maps to zero and every auxiliary variable in its recursive construction maps to zero. The $p$-child then maps to the image of its parent minus the image of its marker; the $q,d$-children map to zero and the $b$-child maps to $1$. Every marker maps either to $0$ or to an $x_\alpha$ with $\alpha<\beta$. Induction on depth shows $\pi_\beta(A)\subseteq A_\beta$. An element of $A\cap F_\beta$ is fixed under $\pi_\beta$, which proves the equality.

For the freeness assertion, the proof of Lemma~\ref{lem:ladder-embedding}, applied just to the indices less than $\beta$, shows that $A_\beta$ has the restricted presentation \eqref{eq:ladder-relations}. There are at most countably many $\delta\in S$ with $\delta<\beta$; enumerate them without repetition. For every tree in this enumeration, choose a natural number $N_\delta$ so large that its ladder tail
$\{\eta_\delta(j):j\geq N_\delta\}$ is disjoint from the entire ladders of all preceding trees. This is possible because there are only finitely many preceding trees at any step and every pair of ladders meets in a finite set. In particular all the chosen tails are mutually disjoint.

In the restricted presentation, eliminate the generators $y_{\delta,w}$ for which $m(w)<N_\delta$, using their defining relations. For each tree this is a finite elimination, done in decreasing order of $m(w)$: all removed generators are expressions in the retained generators and markers, because $m(wa)>m(w)$. No relation indexed by a retained word involves a removed state. Substitution of those expressions thus gives an equivalent presentation with just the tail relations. More explicitly, the homomorphism from the original presentation to the tail presentation is given recursively by these finite expressions for the removed states, and is inverse to the map fixing the retained generators and markers.

Each marker occurring in a tail relation now occurs in precisely one relation and has coefficient $1$. These markers are all distinct and occur nowhere in the products of states. Eliminate them by writing
\[
 x_{\eta_\delta(m(w))}
 =y_{\delta,w}-y_{\delta,wp}y_{\delta,wb}
    +y_{\delta,wq}y_{\delta,wd}.
\]
The remaining generators, which are the tail states and unused markers, have no relations. Substitution of the displayed expressions again gives mutually inverse homomorphisms. Hence $A_\beta$ is free.
\end{proof}

\begin{lemma}\label{lem:global-ladder-nonfree}
The algebra $A$ is not free.
\end{lemma}

\begin{proof}
All generators in \eqref{eq:ladder-relations} can be sent to $0$; hence there is an augmentation $\varepsilon:A\to k$ (a homomorphism restricting to the identity on $k$).

Suppose $A$ is free. Since $k$ is countable, $A$ has cardinality $\aleph_1$: it is generated by $\aleph_1$ elements, and the $x_\alpha$ are a freely generating family of that cardinality by Lemma~\ref{lem:ladder-embedding}. Any free basis must therefore have cardinality $\aleph_1$. Translating each basis element by the negative of its augmentation gives a free basis $(a_\alpha)_{\alpha<\omega_1}$ with $\varepsilon(a_\alpha)=0$. Let $B_\beta$ be the free subalgebra on $\{a_\alpha:\alpha<\beta\}$.

We prove that
\[
 C=\{\beta<\omega_1:A_\beta=B_\beta\}
\]
is closed and unbounded in $\omega_1$. Closure at limits follows from continuity of both chains. For unboundedness, start above any fixed $\gamma<\omega_1$. Both algebras at each countable stage are countable, so any $A_\beta$ lies in a sufficiently large $B_{\beta'}$, and any $B_\beta$ lies in a sufficiently large $A_{\beta''}$. Repeating these two absorptions produces a strictly increasing sequence of countable ordinals whose supremum $\delta<\omega_1$ has $A_\delta=B_\delta$ by continuity. This proves unboundedness and, because $\delta$ is a nonzero countable limit ordinal, also gives a member $\delta\in C\cap S$.

Form the quotient $Q$ of $A$ by the two-sided ideal generated by $A_\delta\cap\ker\varepsilon$. Since $A_\delta=B_\delta$, this is the ideal generated by the $a_\alpha$ with $\alpha<\delta$. Thus $Q$ is freely generated by the remaining $a_\alpha$, with augmentation induced by $\varepsilon$. Denote its augmentation ideal by $\mathfrak m$.

All the markers on the $\delta$-ladder have index less than $\delta$ and so vanish in $Q$. Let $J$ be the ideal of $Q$ generated by the images of $y_{\delta,w}$ for this one tree. Equations \eqref{eq:ladder-relations} give
\[
 y_{\delta,w}=y_{\delta,wp}y_{\delta,wb}-y_{\delta,wq}y_{\delta,wd}
 \quad\text{in }Q.
\]
Every generator of $J$ lies in $J^2$, so $J=J^2$. Moreover $J\subseteq\mathfrak m$. Hence $J\subseteq\mathfrak m^n$ for every $n\geq1$. In a free algebra with generators of augmentation zero, $\mathfrak m^n$ is spanned by words of length at least $n$. Its intersection over all $n$ is zero, and thus $J=0$.

On the other hand, let $U$ be the algebra presented by one tree of states $t_w$ with relations
$t_w=t_{wp}t_{wb}-t_{wq}t_{wd}$. Its root is nonzero: it is a direct limit of free algebras on the successive finite levels, and each transition has a left inverse given by sending the $p$-child to its parent, the $b$-child to $1$, and the other children to zero. The map $A\to U$ sending all markers and all states of other trees to zero and $y_{\delta,w}$ to $t_w$ respects \eqref{eq:ladder-relations}. On $A_\delta$ it agrees with augmentation followed by inclusion $k\to U$ and therefore factors through $Q$. The image of $y_{\delta,\varnothing}$ in $Q$ is nonzero because its image in $U$ is $t_\varnothing\ne0$. This contradicts $J=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kolotov-lvov}]
Consider $(F,A)$ as a structure in the countable language of unital $k$-algebras with a unary predicate for $A$. Its countable substructures $(F_\beta,A_\beta)$ are exact predicate restrictions by Lemma~\ref{lem:countable-ladder}. Starting with any countable stage $\beta_0$, for every formula $\exists t\,\varphi(t,\mathbf a)$ with parameters in $F_{\beta_0}$ true in $(F,A)$, choose one witness. There are only countably many such formulas. All the witnesses lie in $F_{\beta_1}$ for some larger countable ordinal $\beta_1$. Repeat this at each new stage, and put $\beta=\sup_n\beta_n<\omega_1$. The inclusion $(F_\beta,A_\beta)\subseteq(F,A)$ is elementary: atomic formulas agree by exact predicate restriction, Boolean operations preserve agreement, and in the existential step every true formula with parameters in $F_\beta$ already has its witnesses in the next stage after some finite stage containing those parameters. The reverse direction follows from induction on the witness formula.

Both ambient algebras are free. The smaller distinguished subalgebra is free by Lemma~\ref{lem:countable-ladder}, whereas the larger one is not free by Lemma~\ref{lem:global-ladder-nonfree}. Since the pairs satisfy the same first-order sentences, no collection of such sentences can distinguish freeness of the distinguished subalgebra relative to freeness of the ambient algebra.

For the nonunital convention, extend the unital language by one further predicate for the augmentation ideal $F^+$ of $F$, defined using the map sending all its ambient free generators to zero, distinct from the abstract augmentation used in the preceding lemma. Perform the same countable witness closure with both predicates. Then exact restriction gives $(F_\beta^+,A_\beta\cap F_\beta^+)\preceq(F^+,A\cap F^+)$ in the nonunital language: every nonunital formula is obtained by restricting its quantifiers to the added predicate. The ambient augmentation ideals are free nonunital algebras, on the same ambient generators. A unital subalgebra containing $k$ is free if and only if its augmentation ideal is freely generated as a nonunital algebra. In one direction translate a free basis by its augmentation to make the augmentation ideal the positive-degree part; in the other direction adjoin the identity to a free nonunital algebra. Thus the smaller distinguished ideal is free and the larger one is not. This proves the nonunital assertion.
\end{proof}

\section[Multilinear identities over the integers]{A question of L'vov on multilinear identities over the integers}
\label{sec:D267}
L'vov asked, by 1982, whether a ring satisfying an integer polynomial identity of degree \(d\) with relatively prime coefficients necessarily satisfies a multilinear identity of degree \(d\) with a coefficient equal to \(1\) \cite[Problem 2.67]{dn}. The degree of a polynomial is the largest length of its constituent words; a multilinear polynomial of degree \(d\) is homogeneous of degree one in each of \(d\) variables. Rings here may be nonunital. The discussion in \cite[Section 10.1]{d267BRV} concerns a related question without the explicit multilinearity requirement, reports L'vov's degree-\(d^2\) bound, and points to identities over \(\mathbb Z/p^2\mathbb Z\) which couple multilinear and quasilinear components.

\begin{theorem}\label{th:D267}
There exists a finite associative nonunital ring of characteristic four satisfying an integer polynomial identity of degree five with relatively prime coefficients but no multilinear identity of degree five having an odd coefficient.
\end{theorem}

Write \([a,b]=ab-ba\) and put
\[
\begin{aligned}
g(a,b,c,d)&=[a,b][c,d],\\
h(a,b,c,d)&=ab^2[c,d]+b[c,d]a^2+c^2[a,b]d+d^2[a,b]c,\\
f(a,b,c,d)&=g(a,b,c,d)+2h(a,b,c,d).
\end{aligned}
\]
The four words of \(g\) have coefficients \(1\) or \(-1\); the eight words of \(h\) are distinct and have length five. Thus \(f\) has degree five and relatively prime integer coefficients.

Let \(F\) be the free nonunital associative algebra over \(\mathbb Z/4\mathbb Z\) on \(x_0,\ldots,x_4\), modulo all words of length at least eight. Its basis consists of the words of lengths one through seven. Products are concatenated words, or zero if the resulting length is at least eight. Let \(I\) be the two-sided ideal generated by \(f(A,B,C,D)\) for all \(A,B,C,D\in F\), and \(R=F/I\). This ring is finite and satisfies \(f=0\), since every substitution in \(R\) lifts to one in \(F\). The generators of \(I\) have no terms of length less than four, and multiplication cannot decrease word length. Therefore the length-one module embeds in \(R\), which has characteristic four.

\subsection{Monomial evaluations}

Let \(J\) be the ideal generated by \(f(w_1,w_2,w_3,w_4)\), where the \(w_i\) are nonempty basis words of \(F\). We prove \(J=I\). For a summand of \(h\), replace its repeated variable by \(u+v\) and subtract the terms obtained by replacing it by \(u\) and by \(v\) separately. The four resulting mixed terms, in the order in which the summands occur in \(h\), are
\[
 a(uv+vu)[c,d],\quad
 b[c,d](uv+vu),\quad
 (uv+vu)[a,b]d,\quad
 (uv+vu)[a,b]c.
\]
After multiplication by \(2\) in characteristic four, \(2(uv+vu)=2[u,v]\). Since \(2f=2g\) in \(F\), each displayed mixed term multiplied by \(2\), with all its variables replaced by basis words, belongs to \(J\).

For any evaluation of \(f\), expand each argument in the word basis. In a summand of \(h\), the repeated variable either contributes the same word twice or contributes two different words. In the first case \(2\lambda^2=2\lambda\) for its coefficient \(\lambda\in\mathbb Z/4\mathbb Z\), so these terms together with the expansion of \(g\) form a linear combination of monomial evaluations of \(f\). In the second case, group the two orders of the distinct words; their contributions are scalar multiples of the mixed terms above, multiplied by \(2\). Thus \(f(A,B,C,D)\in J\). The opposite inclusion follows from the definition of \(I\).

For a word, its support is the set of indices of the letters occurring in it. For any words \(w_0,w_1,\ldots,w_5\), where \(w_1,\ldots,w_4\) are nonempty and the contexts \(w_0,w_5\) may be empty, every surviving word in
\[
 w_0 f(w_1,w_2,w_3,w_4)w_5
\]
has support \(\bigcup_{i=0}^5\operatorname{supp}(w_i)\). Empty contexts mean that no multiplication is made on that side. These elements span \(I\). Since the word module is a direct sum of its support submodules, its full-support part \(I_{\rm full}\) is spanned by these elements with support \(\{0,\ldots,4\}\).

For \(n=5,6,7\), write \(V_n\) for the \(\mathbb Z/4\mathbb Z\)-module spanned by full-support words of length \(n\). Their ranks are \(120,1800,16800\), respectively, as counted by choosing all words on five letters and discarding those omitting a letter. Put \(W=V_5\) and \(H=V_6\oplus V_7\). The full-support part of \(F\) is \(W\oplus H\). We shall prove
\begin{equation}\label{eq:D267-intersection}
 I_{\rm full}\cap W\ \subseteq\ 2W.
\end{equation}
Indeed, evaluating a multilinear degree-five polynomial at \(x_0,\ldots,x_4\) gives its coefficient vector in \(W\). For an identity of \(R\), this vector is in \(I_{\rm full}\cap W\); by \eqref{eq:D267-intersection} every coefficient is even.

\subsection{Exact finite calculation}

We give an exact calculation in \(H\oplus (W/2W)\). Let \(E_0\) be the image of \(I_{\rm full}\) under the map from \(W\oplus H\) which retains \(H\) and reduces the \(W\)-coordinates modulo two. To prove \eqref{eq:D267-intersection} it suffices to prove
\[
 E_0\cap(0\oplus (W/2W))=0.
\]
The calculation processes a list of generators of \(E_0\), retaining two sets of rows. The first set consists of rows with an odd coordinate in \(H\). Each such row is normalized by a sign so that its leading odd coordinate is \(1\), and the leading parity positions in this set are distinct. A new row with the same leading odd position as an existing row has coefficient \(1\) or \(3\) there; subtract or add the existing row, respectively, to make the coordinate zero. When a new odd pivot is retained, also retain its double, which is even in \(H\) and zero in \(W/2W\).

The second set, comprising rows with all \(H\)-coordinates even, is treated as binary rows by identifying \(2H\) with the vector space \(H/2H\) and retaining their \(W/2W\)-coordinates. Reduce these rows by ordinary binary elimination on the \(H/2H\)-coordinates. Whenever these coordinates reduce to zero, check that the \(W/2W\)-coordinates also reduce to zero. The row operations preserve the generated module. Modulo two in \(H\), the first set has linearly independent leading positions. Hence every combination of the retained rows which is even in \(H\) has even coefficients on the first set. These contributions are combinations of the doubles, already inserted in the second set. Consequently the second elimination checks every possible dependence with zero \(H\)-coordinate.

For the enumeration of the generators, let \(n=\sum_{i=0}^5 |w_i|\). The terms of \(g\) have length \(n\), and those of \(h\) have length \(n+|w_i|\) for some \(1\leq i\leq4\). Full support and the truncation leave only \(n=5,6,7\). For each full-support word of length \(n\) take every five-element subset of \(\{0,\ldots,n\}\) as ordered cut positions. This divides the word into a prefix, four nonempty input words and a suffix. Conversely every substitution and pair of contexts is obtained by concatenating its six words and taking its cut positions. For \(n=7\) the terms of \(h\) are truncated to zero. Interchanging the first two or the last two input words changes the sign of \(g\), so this case requires only lexicographically ordered input pairs.

The following listing implements the two eliminations and the enumeration. For efficiency, a vector over \(\mathbb Z/4\mathbb Z\) is stored in two binary integer masks \((l,h)\), with individual entries given by \(l_j+2h_j\); addition is
\[
 (l,h)+(u,v)=(l\mathbin{\oplus}u,\ h\mathbin{\oplus}v
                  \mathbin{\oplus}(l\mathbin{\&}u)),
\]
where \(\oplus\) is bitwise exclusive-or and \(\&\) is bitwise conjunction. Negation maps \((l,h)\) to \((l,h\mathbin{\oplus}l)\). The code uses only these exact operations. It can be run in Python 3 or with SageMath's Python interpreter (\texttt{sage -python D2\_67.py}).

\begingroup\small
\begin{lstlisting}
# Python 3; also runnable with SageMath's Python (sage -python D2_67.py).
from itertools import product, combinations

# g=[a,b][c,d], with slots a,b,c,d numbered 0,1,2,3.
g = [((0,1,2,3),1), ((0,1,3,2),-1),
     ((1,0,2,3),-1), ((1,0,3,2),1)]
# 2h modulo 4; every displayed word has coefficient 2.
h = [(0,1,1,2,3),(0,1,1,3,2),
     (1,2,3,0,0),(1,3,2,0,0),
     (2,2,0,1,3),(2,2,1,0,3),
     (3,3,0,1,2),(3,3,1,0,2)]

def words(n):
    return [w for w in product(range(5), repeat=n)
            if len(set(w)) == 5]
W5,W6,W7 = [words(n) for n in (5,6,7)]
assert [len(W) for W in (W5,W6,W7)] == [120,1800,16800]
I5 = {w:j for j,w in enumerate(W5)}
IH = {w:j for j,w in enumerate(W6+W7)}

# Z/4 row coefficients stored in two 0/1 bit planes, value l+2h.
def add4(l,h,u,v):
    return l^u, h^v^(l&u)

# A row consists of high coordinates mod 4, and degree-5 parity.
P,E = {},{}                 # odd and even Gaussian pivots
def insert_even(v,b):        # row (2v,b)
    while v:
        j = v.bit_length()-1
        if j not in E:
            E[j] = v,b
            return
        u,c = E[j]
        v,b = v^u,b^c
    assert b == 0           # zero high coordinate forces zero parity

def insert(l,h,b):          # row (l+2h,b)
    while l:
        j = l.bit_length()-1
        if j not in P:
            if (h>>j)&1:    # multiply row by -1: pivot becomes 1
                h ^= l
            P[j] = l,h,b
            insert_even(l,0) # twice the new row
            return
        u,v,c = P[j]
        if not ((h>>j)&1):  # subtract pivot when coefficient is 1
            v ^= u
        l,h = add4(l,h,u,v)
        b ^= c
    insert_even(h,b)

def rows(W,n):
    for w in W:
        # prefix, four nonempty input words, suffix
        for d in combinations(range(n+1),5):
            pre = w[:d[0]]
            A = tuple(w[d[i]:d[i+1]] for i in range(4))
            post = w[d[4]:]
            # At n=7 higher terms vanish; interchanging either pair
            # of inputs changes only the sign of the base row.
            if n==7 and (A[0]>A[1] or A[2]>A[3]):
                continue
            def sub(t):
                return pre+sum((A[i] for i in t),())+post
            lo=hi=b=0
            for t,e in g:
                v=sub(t)
                if n==5:
                    b ^= 1<<I5[v]
                else:
                    k = 1<<IH[v]
                    lo,hi=add4(lo,hi,k,k if e<0 else 0)
            if n<7:
                for t in h:
                    v=sub(t)
                    if len(v)<=7:
                        hi ^= 1<<IH[v]
            yield lo,hi,b

for n,W in ((7,W7),(6,W6),(5,W5)):
    count=0
    for r in rows(W,n):
        insert(*r)
        count+=1
    print(n,count,len(P),len(E),flush=True)
assert (len(P),len(E))==(16280,17465)
print("PASS")
\end{lstlisting}
\endgroup

The output, listing successively the base length, number of rows, number of odd pivots and number of even pivots, is
\begin{center}
\begin{tabular}{r|r|r|r}
 \(n\)& rows & odd pivots & even pivots\\ \hline
 7&253560&14890&14890\\
 6&37800&16280&17325\\
 5&720&16280&17465
\end{tabular}
\end{center}
Every zero high-coordinate dependence has zero degree-five parity. This gives \eqref{eq:D267-intersection} and proves Theorem~\ref{th:D267}.

\section[Nonaxiomatizability of subdirect products of division rings]{Nonaxiomatizability of subdirect products of division rings}

L'vov asked whether the class of subdirect products of division rings is axiomatizable \cite[Problem~2.73]{dn} (recorded by 1982). The original term \emph{subdirect sum} refers to the usual subdirect product, as in the work of Andrunakievich and Andrunakievich \cite{andrunakievich1983subdirect}. They studied an ideal-theoretic characterization of these rings. The proof uses quaternion division specializations as in \cite[Example~5.2]{LamDugas2005}, together with an elementary-equivalence argument for varying numbers of indeterminates. We give a negative answer even when infinitary sentences are allowed.

By a subdirect product of division rings we mean a subring of a direct product of division rings whose coordinate projections are surjective. Equivalently, for each nonzero element there is a surjective homomorphism to a division ring on which the element has nonzero image: taking the product of the chosen homomorphisms gives a subdirect embedding. By $L_{\infty,\kappa}$ we mean the infinitary language allowing set-sized conjunctions and disjunctions and quantification over blocks of fewer than $\kappa$ variables, with fewer than $\kappa$ free variables in any formula. The union of these languages over infinite regular cardinals $\kappa$ is denoted by $L_{\infty,\infty}$.

\begin{theorem}\label{thm:lvov-axiom}
The class of subdirect products of division rings cannot be axiomatized by any set of $L_{\infty,\infty}$ sentences in the language of rings. In particular, it is not first-order axiomatizable.
\end{theorem}

Fix an infinite regular cardinal $\kappa$. Choose an algebraically closed field $k$ of characteristic different from $2$ and cardinality $\lambda>\kappa$, and sets of indeterminates $X\subset Y$ with $|X|=\kappa$, $|Y|=\lambda$. Such a field exists by taking the algebraic closure of a rational function field over $\mathbb Q$ in $\lambda$ variables. Let $t,s$ be two further independent indeterminates. For $Z=X$ or $Y$ define
\[
 C_Z=k[t,t^{-1},s,s^{-1},Z].
\]
Define $R_Z$ as the quaternion algebra over $C_Z$ with basis $1,i,j,ij$, where $i^2=t$, $j^2=s$ and $ij=-ji$. Here $C_Z$ is central. To verify associativity and the asserted basis, let $K_Z=k(t,s,Z)$ and pass to the field $K_Z(\sqrt t)$; the element $t$ is not a square in $K_Z$, as its $t$-adic valuation is $1$ (the order of $t$ in the numerator minus its order in the denominator). Set
\[
 i=\begin{pmatrix}\sqrt t&0\\0&-\sqrt t\end{pmatrix},
 \qquad j=\begin{pmatrix}0&s\\1&0\end{pmatrix}.
\]
The four matrices $1,i,j,ij$ are linearly independent over $K_Z$: the diagonal entries of $a+bi$ and the off-diagonal entries of $cj+dij$ vanish simultaneously only if $a=b=c=d=0$, since $2,\sqrt t,s$ are invertible. Their $C_Z$-span is closed under multiplication by the specified relations. This realizes $R_Z$ as an associative unital ring. In particular $R_X\subset R_Y$.

\begin{lemma}\label{lem:small-quaternion}
The ring $R_X$ has no division-ring quotient.
\end{lemma}

\begin{proof}
Conjugations by $i$ and by $j$ are commuting involutions on $R_X$: their squares are conjugations by the central elements $t,s$, and $ij=-ji$ differs from $ji$ by the central scalar $-1$. On the summands $C_X,C_X i,C_X j,C_Xij$, their eigenvalue pairs are $(1,1),(1,-1),(-1,1),(-1,-1)$ respectively. For $\epsilon,\eta\in\{1,-1\}$ the operator
\[
 \tfrac14(1+\epsilon\,\operatorname{Ad}_i)
          (1+\eta\,\operatorname{Ad}_j)
\]
projects to the corresponding summand, where $\operatorname{Ad}_u$ denotes conjugation by a unit $u$. Every two-sided ideal $I$ is stable under these operators. Since each basis element $1,i,j,ij$ is a unit, multiplication by its inverse shows that each coefficient of every element of $I$ lies in $I\cap C_X$. Conversely $(I\cap C_X)R_X\subseteq I$. Consequently
\[
 I=(I\cap C_X)R_X .
\]
If $R_X/I$ is a division ring, $J=I\cap C_X$ must be maximal in $C_X$: any strictly larger proper ideal of $C_X$ would give a strictly larger proper ideal of $R_X$ by the basis decomposition. Thus $L=C_X/J$ is a field and embeds centrally in $R_X/I$.

We claim that $L=k$. The Laurent polynomial algebra $C_X$ has $k$-dimension at most $\kappa$, because its monomials involve finite supports in a set of cardinality $\kappa$ with finite integer exponents. Its quotient $L$ likewise has dimension at most $\kappa$. If $\alpha\in L$ were transcendental over $k$, the family $(\alpha-a)^{-1}$ indexed by $a\in k$ would be linearly independent over $k$. Indeed, from a relation with finitely many distinct $a_h$ and coefficients $c_h$, clearing denominators yields
\[
 \sum_h c_h\prod_{\ell\ne h}(\alpha-a_\ell)=0.
\]
Transcendence makes this a polynomial identity, and evaluation at $a_h$ forces $c_h=0$. This is a contradiction because $|k|>\kappa$. So $L/k$ is algebraic, and $k$ is algebraically closed. This proves the claim.

In the division ring $R_X/I$, the image of $t$ is now a nonzero scalar in $k$. Choose a square root $a\in k^\times$. Then $(i-a)(i+a)=0$ implies $i=\pm a$ in the quotient, so $i$ is central. But $ij=-ji$ and $i,j$ are units, which gives $2ij=0$, impossible. Hence no such quotient exists.
\end{proof}

\begin{lemma}\label{lem:big-quaternion}
The ring $R_Y$ is a subdirect product of division rings.
\end{lemma}

\begin{proof}
Fix $0\ne r=a+bi+cj+dij\in R_Y$, where $a,b,c,d\in C_Y$. There is a finite subset $\{y_1,\ldots,y_m\}\subset Y$ containing all variables from $Y$ occurring in these four coefficients. Write $K=k(t,s,u_1,\ldots,u_m)$ for the rational function field in independent variables over $k$. The assignment fixing $k,t,s$ and sending $y_h$ to $u_h$ gives an injection on $k[t^{\pm1},s^{\pm1},y_1,\ldots,y_m]$. Since both the set of remaining variables in $Y$ and the field $K$ have cardinality $\lambda$, we may assign values in $K$ to the remaining variables so that the resulting homomorphism $C_Y\to K$ is surjective. (Every element of $K$ can be chosen as the image of some remaining variable.)

The induced homomorphism from $R_Y$ onto the quaternion algebra over $K$ with $i^2=t,j^2=s,ij=-ji$ sends $r$ to a nonzero element, since the coefficient map is injective on its finite support and the quaternion basis remains independent. We prove that this quaternion algebra is a division ring.

The quaternion conjugate of $a+bi+cj+dij$ is $a-bi-cj-dij$. The elements $i,j,ij$ anticommute pairwise and $(ij)^2=-ts$. Thus multiplication in either order cancels all mixed terms and gives the central norm
\[
 N(a,b,c,d)=a^2-tb^2-sc^2+tsd^2.
\]
We show that the norm vanishes only at the zero tuple over $K$. Suppose otherwise, and use the $t$-adic valuation on $K=k(s,u_1,\ldots,u_m)(t)$. Multiply all four coordinates by the same integral power of $t$ so that their minimum valuation is zero. Reduction modulo $t$ in the valuation ring gives $\bar a^2=s\bar c^2$. Since the residue field is $k(s,u_1,\ldots,u_m)$ and $s$ has odd $s$-adic valuation, it is not a square there. Hence $\bar a=\bar c=0$. The terms $a^2$ and $sc^2$ have valuation at least $2$. Dividing the norm equation by $t$ and reducing gives $\bar b^2=s\bar d^2$, so also $\bar b=\bar d=0$. This contradicts the normalization of valuations. Thus every nonzero quaternion has inverse given by its conjugate divided by its nonzero norm.

We have produced, for every nonzero $r$, a surjection from $R_Y$ to a division ring separating $r$ from zero. This is precisely the subdirect-product property.
\end{proof}

\begin{lemma}\label{lem:quaternion-elementary}
The inclusion $R_X\subset R_Y$ is $L_{\infty,\kappa}$-elementary.
\end{lemma}

\begin{proof}
Every element of $R_Y$ has finite support in $Y$, namely the union of the supports of its four coefficients. A tuple of fewer than $\kappa$ elements has support of cardinality less than $\kappa$ by regularity of $\kappa$. Let $\mathbf a$ be such a tuple in $R_X$ and let $\mathbf b$ be such a tuple in $R_Y$. The support of $\mathbf a$ is a set $E\subset X$ of cardinality less than $\kappa$. The union of the supports of $\mathbf b$ is another set of cardinality less than $\kappa$. Choose an injection of its part outside $X$ into the unused part of $X$, avoiding $E$ and the support of $\mathbf b$. Swapping the external variables with their chosen partners defines a permutation of $Y$ fixing $E$ pointwise. This induces an automorphism of $R_Y$ fixing $k,t,s,i,j$ and $\mathbf a$ and sending $\mathbf b$ into $R_X$.

We prove the assertion by induction on formulas. Atomic formulas agree because the inclusion is a ring embedding. Negation and arbitrary set-indexed conjunctions or disjunctions preserve agreement. For an existentially quantified block $\exists\mathbf v\,\varphi(\mathbf a,\mathbf v)$ true in $R_Y$, choose a witness tuple $\mathbf b$ of length less than $\kappa$. Apply the automorphism just constructed to replace $\mathbf b$ by a witness lying in $R_X$ while fixing the parameters. The induction hypothesis makes $\varphi$ true at this witness in $R_X$. Conversely, a witness in $R_X$ gives a witness in $R_Y$ by the induction hypothesis. Universal quantification follows from negation. This proves elementarity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lvov-axiom}]
Suppose a set $\Sigma$ of $L_{\infty,\infty}$ sentences axiomatizes the indicated class. Because it is a set of formulas, there is an infinite regular cardinal $\kappa$ larger than all the cardinalities of free-variable sets and quantified blocks occurring in those formulas and their subformulas. Thus every sentence in $\Sigma$ belongs to $L_{\infty,\kappa}$. Use this $\kappa$ in the construction above.

By Lemmas~\ref{lem:small-quaternion} and \ref{lem:big-quaternion}, the class contains $R_Y$ but not $R_X$; the latter ring is nonzero and has no division quotient. By Lemma~\ref{lem:quaternion-elementary}, the two rings satisfy exactly the same sentences of $L_{\infty,\kappa}$, contradicting the asserted axiomatization. The proof also applies when the identity is omitted from the language, since the relevant structures are then reducts of the same rings.
\end{proof}

\section[Constants of restricted Lie algebras of derivations]{Constants of restricted Lie algebras of derivations}
\label{sec:D2115}

In 1981, Kharchenko \cite[Section~6, Question~1]{D2115Kha}
asked whether the common constants of a finite-dimensional restricted
Lie algebra of derivations of a free associative algebra in positive
characteristic form a free algebra. The question was restated in
\cite{D2115Ferreira}, where a positive answer was given under
additional hypotheses on the derivations.

\begin{lemma}\label{lem:D2115fir}
If $a,b$ are nonzero elements of a free associative unital
$k$-algebra $F$ and $ac=bd$ for some nonzero $c,d\in F$, then the
right ideal $aF+bF$ is principal.
\end{lemma}

\begin{proof}
Write $F=\bigoplus_{i\ge0}V^{\otimes i}$, where $V$ is the vector
space of free generators and $V^{\otimes0}=k$. The highest
homogeneous component of a product of nonzero elements is the
tensor product of their highest components. Thus $F$ is a domain
and the degree of a product is the sum of the degrees.

We induct on $\deg(a)+\deg(b)$, arranging that
$m=\deg(a)\le n=\deg(b)$. Let $\alpha,\beta,\gamma,\eta$ be the
highest homogeneous components of $a,b,c,d$, respectively.
They satisfy $\alpha\otimes\gamma=\beta\otimes\eta$.
Since $\deg(c)=n-m+\deg(d)$, applying a linear functional on
the last $\deg(d)$ tensor factors taking $\eta$ to $1$ gives
$\beta=\alpha\otimes q$ for some nonzero $q\in V^{\otimes(n-m)}$.
This includes $\deg(d)=0$, in which case the functional is defined
on $k$. Put $b'=b-aq$. If $b'=0$ then $bF\subseteq aF$.
Otherwise $\deg(b')<n$, and
\[
 b'd=a(c-qd).
\]
The right factor $c-qd$ is nonzero because $b',d$ are nonzero
and $F$ is a domain. Moreover $aF+b'F=aF+bF$. The induction
applies to $a,b'$. When the sum of the degrees is zero, $a,b$
are nonzero scalars and generate the unit right ideal.
\end{proof}

\begin{theorem}\label{thm:D2115}
For every field $k$ of characteristic $p>0$ there is a nonzero
derivation $D$ of $F=k\langle x,y\rangle$ such that $D^p=0$ and
$\ker D$ is not a free associative algebra. Hence the constants
of a one-dimensional restricted Lie algebra of derivations of a
free associative algebra need not be free.
\end{theorem}

\begin{proof}
Define $D$ by $D(x)=x^p$ and $D(y)=1$, extending to all words by
the Leibniz rule and to $1$ by $D(1)=0$. For every positive integer
$j$, $D(x^j)=jx^{p+j-1}$. In particular $D^2(x)=D^2(y)=0$.
Iterating the Leibniz rule gives
\[
  D^p(ab)=\sum_{i=0}^p\binom pi D^i(a)D^{p-i}(b)
         =D^p(a)b+aD^p(b).
\]
Therefore $D^p$ is a derivation and vanishes on both generators,
so $D^p=0$. The subspace $kD$ is closed under the commutator
and the restricted power $E\mapsto E^p$ on derivations, and
has dimension one.

Set $S=\ker D$ and
\[
   f=x^p,\qquad h=fy-x,\qquad g=yf-x.
\]
These nonzero elements belong to $S$, since $D(f)=0$ and
$D(h)=D(g)=f-x^p=0$. Also
\begin{equation}\label{eq:D2115depend}
               hf=fg,
\end{equation}
because $xf=fx$. If $S$ were a free associative algebra,
Lemma~\ref{lem:D2115fir} would imply that $fS+hS=uS$ for some
nonzero $u\in S$.

Grade the ambient algebra $F$ by the number of occurrences of
$y$. The highest degree for this grading is additive on nonzero
products, as the product of two nonzero highest homogeneous
parts is nonzero in the domain $F$. Since $f$ has degree zero
and is a product $f=uv$ with $v\in S$, both $u$ and $v$
belong to $k[x]$. Factoring $x^p$ in $k[x]$ gives
$u=cx^j$ with $c\in k^\times$ and $0\le j\le p$.
The relation $D(u)=0$ then forces $j=0$ or $p$.
If $j=p$, every word of the product $h=ub$ would begin
with $x^p$, contrary to the nonzero term $-x$ of $h$.
Thus $j=0$, so $u$ is a unit. But evaluation at $x=y=0$
vanishes on $f$ and $h$, hence on $fS+hS$; it does not vanish
on $u$. This contradicts $fS+hS=uS$.
\end{proof}

The construction also works with a derivation preserving the
augmentation ideal $F_+$ of $F$. Define
$D'(x)=x^{2p}$ and $D'(y)=x^p$. Then
$D'{}^2(x)=2p x^{4p-1}=0$ and
$D'{}^2(y)=p x^{3p-1}=0$, so $D'{}^p=0$ as above.
The same elements $f,h,g$ are constants and satisfy \eqref{eq:D2115depend}, because
$D'(f)=0$ and $D'(h)=D'(g)=f^2-x^{2p}=0$.
For the common left divisor $cx^j$, the only possibilities allowed
by $D'(cx^j)=cj x^{2p+j-1}$ are again $j=0,p$.
Thus $\ker D'$ is not free. Its nonunital subalgebra
$F_+\cap\ker D'$ cannot be a free nonunital associative algebra
either, because its unitization is $\ker D'$.

The original paper \cite{D2115Kha} considers outer derivations of
prime rings. The derivation in Theorem~\ref{thm:D2115} is outer
even in the two-sided Martindale quotient ring of $F$, as the
following argument shows.

\begin{proposition}\label{prop:D2115outer}
Let $Q$ be the two-sided Martindale quotient ring of
$F=k\langle x,y\rangle$. Its center is $k$, and no nonzero
scalar multiple of the derivation $D$ in Theorem~\ref{thm:D2115}
is induced by a commutator with an element of $Q$.
\end{proposition}

\begin{proof}
For each $q\in Q$ there is a nonzero two-sided ideal $J$ of $F$
such that $qJ,Jq\subseteq F$. We use the defining faithfulness
property of this quotient ring: an element acting as zero on
a nonzero ideal of the prime ring $F$ is zero in $Q$.

Suppose $\lambda D=[q,-]$ for some $q\in Q$ and
$\lambda\in k^\times$. For $0\ne a\in J$ put $b=qa$ and $c=aq$.
Since $D(x^{pN})=D(y^{pN})=0$ for all positive integers $N$,
the element $w=x^{pN}y^{pN}$ commutes with $q$. Hence
\begin{equation}\label{eq:D2115spacer}
                  cwa=awb .
\end{equation}
Take $pN$ greater than the length of every word occurring in
$a,b,c$. On the finite span of the tensors of words occurring
in $c\otimes a$ and $a\otimes b$, the linear map
$u\otimes v\mapsto uwv$ is injective. Indeed, if two such
concatenations have different prefix lengths, their difference
in prefix lengths is strictly between $0$ and $pN$. Immediately
after the first central $x^{pN}$ block, one concatenation then has
the letter $y$ and the other still has the letter $x$. If the
prefix lengths are equal, equality of concatenations forces both
prefixes and both suffixes to agree.

Equation \eqref{eq:D2115spacer} thus gives $c\otimes a=a\otimes b$. Applying a
linear functional taking $a$ to $1$ on either tensor factor shows
that $b=c=\mu_a a$ for some $\mu_a\in k$, possibly zero.
This holds for every nonzero $a\in J$. The linear map $a\mapsto qa$
preserves each one-dimensional subspace of $J$, and application
to the sum of two linearly independent elements shows that the
scalars are equal; the one-dimensional case is immediate.
Thus $q-\mu$ annihilates $J$ for some $\mu\in k$, and $q=\mu$.
This is incompatible with $\lambda D\ne0$.

If $q$ is central in $Q$, the same argument applies since it
commutes with every $w\in F$. It gives $q\in k$.
\end{proof}

Ferreira, Murakami and Paques \cite[after Corollary~3.5]{D2115FMP}
formulated in a 2003 preprint, published in 2004, the analogous question for a finite-dimensional
Hopf algebra acting on a free associative algebra.

\begin{corollary}\label{cor:D2115Hopf}
Over every field of positive characteristic the invariant subalgebra
of a free associative algebra under a faithful action of a
finite-dimensional Hopf algebra need not be free.
\end{corollary}

\begin{proof}
Let $H=k[t]/(t^p)$, with
$\Delta(t)=t\otimes1+1\otimes t$, $\varepsilon(t)=0$ and
antipode $t\mapsto-t$. These define a Hopf algebra: the
$p$th power of $\Delta(t)$ is zero in $H\otimes H$ by the
characteristic-$p$ binomial formula, and the Hopf identities
hold on the generator. Its dimension is $p$. Let $t$ act on
$F=k\langle x,y\rangle$ as $D$ of Theorem~\ref{thm:D2115}.
The relation $D^p=0$ gives an $H$-module, and the iterated
Leibniz rule gives
\[
 t^i\cdot(ab)=\sum_{j=0}^i\binom ij
             (t^j\cdot a)(t^{i-j}\cdot b),
 \qquad t^i\cdot1=\varepsilon(t^i)1.
\]
Thus $F$ is an $H$-module algebra.
The action is faithful: for $0\le r<p$, $D^r(y^r)=r!\ne0$
and $D^s(y^r)=0$ for $s>r$. A nonzero polynomial in $D$ of
degree less than $p$, with smallest nonzero index $r$, acts
nontrivially on $y^r$. Finally, an element of $F$ is invariant
under $H$ exactly when it belongs to $\ker D$, which is not free.
\end{proof}

\section[Capelli identities and dimension]{A question of Grishin on Capelli identities and dimension}
\label{sec:D332}
Let \(k\) be a field, let \(\mathcal M_k(n)\) be the variety generated by all \(n\)-dimensional \(k\)-algebras, including nonassociative algebras, and let \(\mathsf{Ass}_k\) be the variety of associative \(k\)-algebras. Grishin asked in 1993 whether \(\mathcal M_k(n)\cap\mathsf{Ass}_k\) is defined within \(\mathsf{Ass}_k\) by the Capelli identity of order \(n+1\) \cite[Problem 3.32]{dn}. The printed formula on p.~51 omits the permutation sign; in his subsequent work on model algebras and representability indices \cite{d332Grishin}, Grishin studies varieties defined by the signed Capelli polynomial. In the usual notation, this polynomial of order \(m\) is
\[
 C_m(x;y)=\sum_{\sigma\in S_m}\operatorname{sgn}(\sigma)
 y_0x_{\sigma(1)}y_1\cdots y_{m-1}x_{\sigma(m)}y_m,
\]
and the standard polynomial \(s_m(x)\) is the signed sum with the \(y\)'s omitted. Both are alternating in the \(x\)-variables over every field. With the unsigned formula printed in the notebook, the proposed equality already fails over \(\mathbb Q\): the algebra \(\mathbb Q^n\) belongs to the intersection, whereas evaluation of that formula with all arguments equal to the unit gives \((n+1)!1\ne0\). For the usual signed identity, the opposite containment fails even for unital associative algebras satisfying all substitutions in \(C_{n+1}\).

\begin{theorem}\label{th:D332}
For every field \(k\), there is a \(511\)-dimensional unital associative \(k\)-algebra satisfying the Capelli identity of order six but not belonging to \(\mathcal M_k(5)\). If \(\operatorname{char}k\ne3\), there is also a \(31\)-dimensional unital associative \(k\)-algebra satisfying the Capelli identity of order four but not belonging to \(\mathcal M_k(3)\).
\end{theorem}

\begin{lemma}\label{lem:D332-trace}
If \(V\) is an \(n\)-dimensional vector space over \(k\), \(\Phi:V^n\to V\) is alternating and multilinear, and \(D:V\to V\) is linear, then
\[
 \sum_{i=1}^n\Phi(v_1,\ldots,v_{i-1},D v_i,v_{i+1},\ldots,v_n)
    =\operatorname{tr}(D)\Phi(v_1,\ldots,v_n).
\]
\end{lemma}
\begin{proof}
The sum on the left is multilinear and alternating: if two arguments coincide, the terms with neither of these arguments replaced by their \(D\)-images vanish, and the two remaining terms cancel by alternation. Thus it suffices to evaluate on an ordered basis \(e_1,\ldots,e_n\). Writing \(D e_i=\sum_j d_{ji}e_j\), each summand with \(j\ne i\) contains two equal arguments and vanishes. The surviving sum is \(\sum_i d_{ii}\Phi(e_1,\ldots,e_n)\), as required.
\end{proof}

In an arbitrary algebra, define \(S_m\) to be the signed alternation of the left-normed product of \(m\) arguments. With \(L_a(v)=av\), take
\(D=L_aL_b-L_bL_a\) and \(\Phi=S_n\) in Lemma~\ref{lem:D332-trace}. The trace of \(D\) vanishes, because in matrix coordinates \(\operatorname{tr}(UV)=\sum_{i,j}U_{ij}V_{ji}=\operatorname{tr}(VU)\). Thus all \(n\)-dimensional algebras satisfy the polynomial identity
\begin{equation}\label{eq:D332-trace}
 \sum_{i=1}^n S_n(x_1,\ldots,x_{i-1},
 a(bx_i)-b(ax_i),x_{i+1},\ldots,x_n)=0.
\end{equation}
Identities are preserved under products, subalgebras and homomorphic images, so \eqref{eq:D332-trace} holds in the generated variety \(\mathcal M_k(n)\).

On an associative algebra \(S_m=s_m\) and \(a(bx)-b(ax)=[a,b]x\). When \(n=r+1\) is odd, substitute \(x_{r+1}=1\) in a unital associative member of \(\mathcal M_k(n)\). The identity \(s_{r+1}(u_1,\ldots,u_r,1)=s_r(u)\) follows by inserting the unit in the \(r+1\) possible positions: their signs sum to \(1\). Writing \(c=[a,b]\) yields
\[
 \sum_{i=1}^r s_r(u_1,\ldots,u_{i-1},cu_i,u_{i+1},\ldots,u_r)
       +s_{r+1}(u_1,\ldots,u_r,c)=0.
\]
The first sum inserts \(c\) just before one of the \(u\)'s in each ordered product; the second inserts \(c\) at position \(j\) with sign \((-1)^{r+1-j}\). Consequently the left side is
\begin{equation}\label{eq:D332-eval}
 T_n(c;u)=2\sum_{\sigma\in S_r}\operatorname{sgn}(\sigma)
 \sum_{\substack{1\le j\le r-1\\j\text{ odd}}}
 u_{\sigma(1)}\cdots u_{\sigma(j-1)}
 c u_{\sigma(j)}\cdots u_{\sigma(r)}+s_r(u)c .
\end{equation}

For a positive integer \(L\), let \(B_L=k\langle a,b\rangle/(a,b)^L\), where the free algebra is unital and the ideal consists of the linear span of words of length at least \(L\). Its basis consists of the words of lengths \(0,\ldots,L-1\), including the empty word \(1\). Hence its dimension is \(2^L-1\), and products of words with combined length at least \(L\) are zero.

We verify \(C_4=0\) on \(B_5\) and \(C_6=0\) on \(B_9\). By multilinearity it is enough to evaluate all arguments on basis words. If two \(x\)-arguments coincide the alternating sum vanishes, so assume they are distinct. With every \(x\)-argument nonempty, at most two have length one. Thus the sum of their lengths is at least six for \(C_4\), or ten for \(C_6\); every product is truncated to zero. With exactly one empty \(x\)-argument the corresponding lower bounds are four and eight. If any \(y\)-argument is nonempty, truncation again kills every term. Otherwise \(C_m=s_m\) on the given tuple. Inserting the unit in the \(m\) positions of any ordered product of the other arguments shows \(s_m(x_1,\ldots,x_{m-1},1)=0\) when \(m\) is even: the insertion signs sum to zero. Permuting the arguments gives the same assertion with the unit in any position. This proves the required Capelli identities.

For \(n=3\), \eqref{eq:D332-eval} becomes
\[
 T_3(c;u_1,u_2)=2c[u_1,u_2]+[u_1,u_2]c.
\]
With \(u_1=a,u_2=b\) its value in \(B_5\) is
\(3(ab-ba)^2=3(abab-abba-baab+baba)\).
These are four distinct basis words. The value is nonzero if \(\operatorname{char}k\ne3\), proving \(B_5\notin\mathcal M_k(3)\).

For \(n=5\), take \(u=(a,b,aa,ba)\) in \(B_9\). In \eqref{eq:D332-eval} we compute the coefficient of the surviving word \(w=aabbaaab\). Since \(w\) begins with \(aa\), no term with \(c\) at the beginning contributes. In a summand with \(c\) following the first two \(u\)-words, those two words must give a prefix of length two, three or four. Length two is impossible because the two words \(a,b\) do not give \(aa\). Length four is impossible because \(aa,ba\) do not give \(aabb\). For length three the only pair giving \(aab\) is \(aa,b\). Then \(c\) would contribute \(ba\), and the remaining words \(a,ba\) cannot give the remaining suffix \(aab\) in either order. Thus neither type of interior insertion contributes. Finally, in \(s_4(u)c\) the last block must be \(ab\), since it is the suffix of \(w\). The prefix \(aabbaa\) can be formed only in the order \(aa,b,ba,a\): starting with \(a\) would require the next word to be \(aa\) and give \(aaa\); starting with \(aa\) leaves \(bbaa\) and then forces \(b,ba,a\). This order is the even permutation \((3,2,4,1)\), and the \(ab\) term of \(c\) has sign \(+1\). Therefore the coefficient of \(w\) is \(1\) in every characteristic. It follows that \(B_9\notin\mathcal M_k(5)\), completing the proof of Theorem~\ref{th:D332}.

Every \(n\)-dimensional algebra satisfies the left-normed alternation of the Capelli word in its \(n+1\) marked inputs, since these inputs are linearly dependent. On associative members this is precisely \(C_{n+1}\). It follows that the containment of \(\mathcal M_k(n)\cap\mathsf{Ass}_k\) in the associative variety given by \(C_{n+1}=0\) is strict at \(n=5\) for every field, and also at \(n=3\) if \(\operatorname{char}k\ne3\).

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}